\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{booktabs,array,longtable,enumitem,microtype,xcolor}
\usepackage{needspace,hyperref,bookmark}
\definecolor{inklink}{RGB}{27,72,108}
\hypersetup{colorlinks=true,allcolors=inklink,bookmarksnumbered=true,bookmarksdepth=2,
  pdftitle={Treewidth and Pathwidth per Edge},
  pdfsubject={Computer-assisted bounds for finite simple undirected graphs},
  pdfkeywords={treewidth, pathwidth, sparse graphs, random regular graphs, Gaussian processes}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\AddToHook{env/lemma/before}{\Needspace{3\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{3\baselineskip}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\pw}{\operatorname{pw}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathsf H}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\one}{\mathbf 1}
\newcommand{\guardheight}{0.25655}
\newcommand{\lowerwidth}{0.10262}
\newcommand{\upperwidth}{0.11428743}
\newcommand{\regwidth}{0.10939883}
\setlist{topsep=4pt,itemsep=2pt}
\allowdisplaybreaks[1]
\title{Treewidth and Pathwidth per Edge}
\author{Contributed by Radu Curticapean, with no claim of authorship}
\date{}
\begin{document}
\begin{center}
{\LARGE \csname @title\endcsname\par}
\smallskip
\csname @author\endcsname
\end{center}

\begin{abstract}
How large can the treewidth or pathwidth of a simple graph with $k$ edges be?
For every sufficiently large $k$, some such graph has treewidth at least
$0.10262k-O(1)$. Every such graph has pathwidth at most $0.11428743k+o(k)$.
For regular graphs the upper bound drops to $0.10939883k+o(k)$, uniformly in the degree.
For the lower bound we show that a tree decomposition of small width would force a
separation that resists local improvements. Counting and spectral estimates rule out
such separations in random five-regular graphs with high probability.
For the upper bound we use Gaussian scores on a covering tree to order the edges
of the graph. The proofs use computer-assisted bounds on finite families of inequalities.
\end{abstract}

\section{Widths with an edge budget}\label{intro}
A tree decomposition assigns a set of vertices, called a bag, to each node of a tree.
Each graph vertex must occur in a nonempty connected subtree of bags,
and some bag must contain both ends of each edge. The width is the largest bag size minus one.
Treewidth minimizes this quantity over all tree decompositions. Pathwidth requires the tree of bags to be a path.
Let $T(k)$ and $P(k)$ be the largest treewidth and pathwidth, respectively, among finite simple undirected
graphs with exactly $k$ edges. We can discard isolates and add disjoint edges, so using at most $k$ edges
gives the same maxima for $k\ge1$.

\begin{theorem}\label{main}
For every sufficiently large $k$,
\[
       \lowerwidth\, k-O(1)\ \le\ T(k)\ \le\ P(k)\ \le\ \upperwidth\,k+o(k).
\]
The lower bound holds with probability tending to one for a uniform simple five-regular graph
on $2\lfloor k/5\rfloor$ vertices padded with at most four edges.
If $G$ is regular with $k$ edges, then $\pw(G)\le\regwidth\,k+o(k)$, uniformly in the degree.
\end{theorem}

Thus the infimum of $c$ for which $T(k)\le ck+o(k)$ lies in the displayed interval.
Determining this number remains open. We do not assume that $T(k)/k$ converges,
or that its limsup agrees with that for pathwidth.
Appendix~\ref{coreapp} shows that both limsups are unchanged on
restricting all degrees to the interval $[4,9]$.

The qualification $o(k)$ matters. A bound $T(k)\le ck$ for \emph{every} $k\ge1$
requires $c\ge1$ by considering one edge. Conversely, choose one endpoint per
edge and put the resulting vertex cover in every bag. Give each remaining vertex
its own bag with the cover. This gives $P(k)\le k$.

\paragraph{Earlier bounds.}
Rossmanith discussed the dependence of both widths on the edge count
at GROW 2005~\cite{sparse-grow}. Scott and Sorkin proved the treewidth
bound $(13/75+o(1))k$~\cite[Corollary~21]{sparse-scott}.
Kneis, M\"olle, Richter and Rossmanith bounded pathwidth by
$k/5.769+O(\log n)$ on $n$ vertices~\cite{sparse-kmrr}.
Gaspers obtained $7k/48+o(n)$ for pathwidth by sweeping correlated
Gaussian labels~\cite[Corollary~1.4]{sparse-gaspers}. Removing isolates
leaves at most $2k$ vertices, so both error terms are $o(k)$.
An \href{https://github.com/radomite/algebraic-complexity/blob/d62ae1bc49099cc1dd6f75e67484ee4adf797024/pathwidth/sparse-graph-width.pdf}{earlier version}
gave $0.30109/3$ and $0.126075$ for the two endpoints by constructing a bramble
in a random six-regular graph and optimizing an ordering of vertices.

\paragraph{Two roles for local decisions.}
A bag separates the outside vertices into groups with no edges between them.
A balanced bag can be hard to improve simply because moving one vertex destroys balance.
Section~\ref{descent} obtains a separation in which a local improvement can ignore the sizes
of the groups. On the upper side a Gaussian score tells us when a vertex becomes available.
We can still wait to use its edges. Section~\ref{ordering} turns decisions at individual
thresholds into one path decomposition. Section~\ref{replay} describes the finite certificates.
The appendices derive their inequalities.

\paragraph{Why mix estimates?}
Two vertices of degree five can have different numbers of neighbors of
degree six. A rule for estimating the cost of the sweep may give a sharp
bound at one of these vertices and a poor bound at the other. We can
average several estimates of the same sweep before taking the worst local
configuration. We then split each edge charge between its endpoints.
The split may depend on the degrees around each endpoint. This leaves a
finite system of linear inequalities, even though the law of the covering
tree is unknown. Appendix~\ref{incidence} gives the inequalities and
Appendix~\ref{chords} extends their bounds from finitely many thresholds
to the whole sweep.

\paragraph{Matching counts.}
The least dimension of Weisfeiler--Leman refinement that determines the number of ordinary
$k$-edge matchings is exactly $T(k)$ for $k\ge1$. Arvind et al.\ proved sufficiency of the
hereditary treewidth bound~\cite[Corollary~3.3]{sparse-arvind}. Neuen proved necessity~\cite[Theorem~3]{sparse-neuen}.
For a subgraph count with pattern $F$, the criterion at dimension $j\ge1$ is that every
edge- and vertex-surjective homomorphic image of $F$ have treewidth at most $j$.
An image of $kK_2$ has at most $k$ edges. Conversely, for a graph with $k$ edges and no isolates,
map the endpoints of the $i$th copy of $K_2$ to the ends of its $i$th edge.

\paragraph{Contribution and disclosure.}
Radu Curticapean directed the investigation. AI systems, including Astra 6.2,
developed the arguments, prepared the computational checks and wrote the paper.
No claim of authorship or priority is made.

This edition presents the bounds and certificates of the
\href{https://github.com/counthom/graph-width/blob/b4257f005c5d36ee099360d12cf4c54574651889/sparse-graph-width.pdf}{16 December 2026 version}.
Section~\ref{replay} links to the programs and data.
The article is available under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\section{Local improvements forced by a decomposition}\label{descent}
We first extract the property of a small decomposition that we will test in
a random graph. Think of one bag as a set of guards. The branches of the
decomposition tree partition the other vertices into groups separated by the
guards. We will show that for some separation, every small change that releases
more guards than it adds must touch one of a few exceptional vertices.

Label each vertex by a symbol in $\{1,2,3\}$ or by $0$. The vertices labeled $0$ are
\emph{guards}, and their number is the cost. The labeling is admissible if no edge joins
different nonzero symbols. A move changes an admissible labeling to another one. Its support
is the set of vertices whose labels change. It improves the labeling if it strictly reduces the cost.

\begin{lemma}\label{winner}
Let $G$ have $n$ vertices and maximum degree $\Delta$. Let $r\ge2$ and $h_0,h$ be nonnegative
integers with $h<n$. Suppose every admissible labeling of cost at most $h_0$
has a symbol on more than $n/2+r$ vertices. If $\tw(G)+1\le h$, there is an admissible
labeling of cost in $(h_0,h]$ and a set of at most $2r(\Delta+1)$ vertices meeting the support
of every improving move of size at most $r$.
\end{lemma}

\begin{proof}
Suppose every labeling of cost in $(h_0,h]$ has an improving move of size at most $r$
avoiding any prescribed set of at most $2r(\Delta+1)$ vertices. Give each labeling of cost
at most $h$ a winning symbol, subject to two requirements.
\begin{enumerate}[beginpenalty=10000,midpenalty=10000]
\item Labelings differing on at most $r$ vertices have the same winner.
\item Applying any map on the three symbols, fixing $0$, maps the winner to the new winner.
\end{enumerate}
Use the majority through cost $h_0$. Induct on the cost $j>h_0$. Take the winner after
any improving move of size at most $r$. To compare two moves, take a third avoiding the
closed neighborhoods of their supports. It commutes separately with both, since there is
neither overlap nor adjacency. The two composites, the third endpoint and the first two
endpoints are below cost $j$. Their winners agree by induction.

For a pair of labelings differing in at most $r$ positions, with larger cost $j$,
choose at the more expensive one an improving move avoiding the closed neighborhood of
their difference set. The same change is admissible and improving at the other labeling.
Induction on the resulting pair proves the first requirement.
The image of an improving move still improves and has no larger support, giving the second.
The winner must be present, since mapping any missing symbol to a present one can leave the labeling unchanged.

Take a tree decomposition with bags of size at most $h$. Replace high-degree nodes by
trees of copies of their bags to obtain maximum degree three. Between adjacent bags delete
vertices exclusive to the first bag one at a time, then add those exclusive to the second.
These changes preserve the decomposition axioms. At each node guard its bag and label
all other vertices by their branch of the tree. Each such vertex is confined to one branch by
connectedness of its occurrences. Edge coverage gives admissibility. Direct the node to its
winning branch. Across any edge, coarsen the symbols on both sides to name the two sides
of that edge consistently. The coarsened labelings differ only on the symmetric difference
of the bags, so they have the same winner. The two endpoints therefore cannot point at each
other. A finite tree in which every vertex points to a neighbor must have such a pair.
\end{proof}

\subsection{The random graph and the limiting separation}\label{typical}
Take a uniform pairing of five distinguishable ports at each of $n$ vertices, with $n$ even.
Simplicity has probability bounded away from zero~\cite{sparse-janson}, and conditioning on it
gives the uniform simple graph. We use natural logarithms and write $\HH$ for Shannon entropy.
A first-moment estimate of the kind used for isoperimetry by Kolesnik and Wormald~\cite{sparse-kw}
gives the following starting point.
\begin{lemma}\label{major}
With probability tending to one, every admissible labeling of cost at most $.18n$ has
a symbol on more than $.501n$ vertices.
\end{lemma}
\begin{proof}
Otherwise take the largest group and the union of the others. They are anticomplete,
with densities at least $.82/3$ and $.82-.501$, respectively. Trim to total density $.82$
up to rounding, keeping both densities at least $1/4$. Let $p=(a,b,s)$ with
$a\in[.25,.41]$, $b=.82-a$ and $s=.18$.
For a symmetric table $P$ of endpoint labels at a uniform oriented edge
with marginal $p$ and $P_{12}=0$, the expected count has log rate
$\tfrac52\HH(P)-4\HH(p)$ per vertex, up to $o(1)$.
Indeed, assign the labels, choose the neighbor labels at the ports within each class,
then match reverse classes by bijections and diagonal classes by pairings.
Their respective rates by Stirling's formula are $\HH(p)$,
$5(\HH(P)-\HH(p))$ and $-\tfrac52\HH(P)$ after dividing by the total pairing count.
Using a product of positive weights $t=(x,y,z)$ on allowed pairs bounds the rate by
\[
  \tfrac52\log\big((x+y+z)^2-2xy\big)+
             \sum_{i=1}^3 p_i(4\log p_i-5\log t_i).
\]
For fixed weights this is convex in $a$. The starting check in Section~\ref{replay}
bounds both endpoints of each of 160 intervals of length $.001$ by $-.0353$,
with separate weights per interval. Rounding perturbs the rate by $o(1)$ and the number of tables is polynomial.
\end{proof}

Set $L=.18$, $H=\guardheight$. Suppose that $\tw(G)\le Hn$ on a subsequence
of simple graphs satisfying the high-probability properties used below.
Apply Lemma~\ref{winner} with $r=\lfloor\sqrt n\rfloor$, $h_0=\lfloor Ln\rfloor$
and $h=\lfloor Hn\rfloor+1$. Root the resulting labeled graph at a uniform
vertex, retaining port numbers. Take a subsequence along which the distributions of
the balls of every fixed radius converge. This is possible by compactness, since each
radius has only finitely many records. For each fixed radius the fraction of vertices
whose balls are not trees tends to zero with high probability. Exposing a fixed ball
in a random pairing gives collision probability $O(1/n)$. Thus the limit is a labeled
five-regular tree. Reversing a uniformly chosen incident edge preserves its oriented-edge
law, by counting in the finite graphs.

The limiting density $s$ of guards belongs to $[L,H]$. Almost surely there is no
improvement of finite support anywhere on the limiting tree. Each such improvement,
including the check at its boundary, is visible in some finite ball. The fraction of roots
whose ball meets the exceptional set in Lemma~\ref{winner} tends to zero at each fixed radius.
A countable union over radii suffices. Observe that the finite lemma also precludes much
larger changes away from that set. We will use this for changes of order $\log n$.

\subsection{The four possible messages}\label{msgs}
On the tree, cut $vu$ and consider the side containing $v$. Let $m_{vu}(a)$ minimize
the change in guard count on this side over changes of finite support, requiring compatibility
with label $a$ at $u$ and charging nothing for $u$.
We have $-1\le m_{vu}(0)\le0$, since guarding $u$ makes the two sides independent,
and $m_{vu}(0)\le m_{vu}(a)\le m_{vu}(0)+1$, since we may guard $v$.
All minima are attained by integrality.
The differences $m_{vu}(a)-m_{vu}(0)$ are represented by a message $w_{vu}$.
Message $0$ means that all differences vanish. Message $i\ne0$ means that the
difference is one exactly at $a\notin\{0,i\}$.

\begin{lemma}\label{rec}
To send a message from $v$ to $u$, inspect the other incoming messages at $v$.
If there is just one distinct nonzero symbol, send that symbol. Otherwise send zero.
Let $D_v$ indicate at least two distinct nonzero incoming symbols and $B_{vu}$ indicate
two different nonzero messages along the two directions of an edge. Then
\[
             s=\E\left[D_v-\tfrac12\sum_{u\sim v}B_{vu}\right].
\]
\end{lemma}
\begin{proof}
First restrict changes to a finite branch, fixing the exterior at its actual labels.
A fixed nonzero boundary label prohibits every different nonzero symbol next to it.
At a vertex we can pay one for a guard or pay the penalties for a chosen symbol.
With no nonzero messages all symbols work for free. With just one kind, only that
symbol works for free. With two or more kinds, the cheapest cost is one whatever
the parent requires. Subtract the old guard cost and add the common incoming base
costs. This proves the claimed representation recursively, including at the boundary.
On enlarging the branch each of the four minima stabilizes, proving the rule on the tree.

Minimizing over the whole tree by splitting at a vertex and then at an edge gives
\[
  0=\sum_{u\sim v} m_{uv}(0)+D_v-\one_{\{v\text{ is a guard}\}},\qquad
  0=m_{uv}(0)+m_{vu}(0)+B_{vu}.
\]
In the edge formula a side sending $i$ has a unique cheapest root choice $i$
and can use a guard for one extra unit. A side sending zero can either use a guard
for free or accommodate any symbol for free. The base costs are bounded, so the
reversal identity passes from finite branches to their limits by bounded convergence.
Averaging the two formulas proves the equality.
\end{proof}

A vertex of type $A_i$ has just one distinct nonzero incoming symbol $i$. It is
\emph{fixed}, since any change of cost zero must preserve its label $i$ by the
root minimization. It sends $i$ to all its neighbors, except that it replies zero to a
unique sender if it has exactly one. Such a sender is itself fixed of the same type.
More generally, every edge between fixed vertices joins the same type.
Every fixed vertex receives a message from another fixed vertex.
A nonzero message answered by zero can only come from a fixed vertex, by the recursion.

Call all other vertices \emph{exterior}, and an edge with $B_{vu}=1$ \emph{marked}.
Every fixed neighbor of an exterior vertex sends its symbol and receives zero.
At an exterior vertex an outgoing nonzero message is possible only when removing that
edge leaves just one of two incoming kinds, with the removed kind occurring once.
That edge is marked. The following table is exhaustive. Its last column is the
contribution in Lemma~\ref{rec}.
\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule
Type & Fixed neighbors & Marked edges & Contribution\\
\midrule
$C$ & All three kinds, or two with at least two of each & 0 & $1$\\
$X_i$ & Only kind $i$, at least two & 1 & $1/2$\\
$Z$ & None & 0 or 2 & $0$\\
\bottomrule
\end{tabular}
\end{center}
An $X_i$ sends $i$ on its marked edge and receives some $j\ne i$.
A $Z$ with two marked edges uses the same pair in opposite orientations.
All remaining exterior-to-exterior edges have zero messages both ways.
By reversal the $X_i$ sending to $j$ and the $X_j$ sending to $i$ have equal densities.
Using letters also for densities, $s=C+\frac12\sum_i X_i$.

\subsection{Three necessary tests}\label{tests}
An ordered star $T$ records the incoming messages in port order. They determine
the outgoing messages. At a uniform port let $S$ be the ordered pair of outgoing and
incoming messages. Its distribution $P$ satisfies $P_{ij}=P_{ji}$.
The following conditions on this table are simultaneous.
\begin{enumerate}
\item \emph{Counting.} The log rate
\begin{equation}\label{rate}
                       E=\HH(T)-\tfrac52\HH(P)
\end{equation}
is nonnegative. The same applies after erasing marks (replacing both messages there
by zero), and to every fixed-radius refinement by full neighborhood records.
\item \emph{Forests.} For a pair of different symbols $i,j$, first join a fixed vertex
having a unique sender to that sender, its parent. Use just the parent edges of type $i$.
Join two fixed vertices of type $i$ also when they are the only two such neighbors of
a $C$ whose other fixed neighbors are of type $j$, or of an $X_i$ receiving $j$ along
its marked edge. Keep these latter edges subdivided at the exterior vertex.
In finite approximations the resulting graph needs only $o(n)$ edge deletions to
become a forest. Appendix~\ref{forestapp} proves this and counts the probability cost.
\item \emph{Spectrum.} Refining the records one radius at a time spends part of $E$ at
each step. This limits how much the opposite branches can depend on one another.
If they are too nearly independent, a linear combination of functions on successive
balls violates the adjacency eigenvalue bound of Friedman~\cite{sparse-friedman,sparse-bordenave}.
Appendix~\ref{spectralapp} gives the inequality used for this test.
\end{enumerate}

Here is the counting justification, including the passage from the limit.
For any fixed finite alphabet of ordered vertex records, with a state prescribed at each
port and an involution reversing states, assign the records and match the opposite
classes. A self-reversing state uses an ordinary pairing. Stirling's formula gives
\eqref{rate} up to $O(\log n/n)$ in the log expectation per vertex.
With probability tending to one every realized table has rate at least $-o(1)$,
since there are polynomially many tables. If $p_t$ are the frequencies of unordered
stars and $M_t$ are their numbers of orders, we may use the upper bound
\begin{equation}\label{unordered}
               \mathcal E=-\sum_t p_t\log(p_t/M_t)-\tfrac52\HH(P)
                   \ \ge\ E.
\end{equation}
We use $0\log0=0$ throughout. To realize the limiting message law, use branch
minimizations of fixed depth on tree neighborhoods and increase the depth sufficiently
slowly. Stabilization and local convergence give vanishing fractions of recursion errors.
Port states include the messages actually sent in each direction and so match exactly
under reversal. Include inconsistent words as extra symbols. Their contribution vanishes
by continuity. The same approximation works for any fixed refinement, by bounded degree.
The count concerns \emph{all} assignments of these finite records and requires no
assumption about how they were found.

\begin{proposition}[Finite exclusion]\label{exclusion}
Let $a_i$ denote the masses of $A_i$, numbered in decreasing order. Let $R$ be
the fraction of ports on edges with both endpoints exterior. The counting and forest
tests exclude $L\le s\le H$ outside
\begin{equation}\label{narrow}
 .277\le a_2\le a_1\le .36,\quad a_3\le .001,\quad
 .59\le a_1+a_2\le .665,\quad .09\le R\le .16.
\end{equation}
In this remaining region the counting and spectral tests exclude the same range.
\end{proposition}
\begin{proof}
Appendix~\ref{priceapp} bounds the ordinary exponent and the exponent with the
two forest conditions for $(1,2)$ and $(2,1)$. Appendix~\ref{sectorapp} bounds the
remaining entropy budget in \eqref{narrow} and tests the spectral inequality on the
whole region. The finite covers and their outcomes are in Section~\ref{replay}.
The two different penalties are never added on one table.
\end{proof}

To conclude the lower bound, if the probability of $\tw(G)\le Hn$ did not tend
to zero, it would be bounded below on a subsequence. Intersect with the high-probability
events above and in the appendices. For countably many tolerances, radii, finite alphabets
and auxiliary parameters, impose increasingly many fixed events sufficiently slowly.
For the forest probabilities one may use rational parameters and continuity.
We could then take a sequence of counterexamples and extract the impossible limiting
table of Proposition~\ref{exclusion}. This proves $\tw(G)>Hn$ with high probability
in the simple model. With $n=2\lfloor k/5\rfloor$, adding disjoint edges to reach $k$
gives $2Hk/5-O(1)$, as required.

\section{One order of the edges}\label{ordering}
Assign each edge a real time. At each vertex span the incident times by a closed
interval. The vertices whose intervals contain a given point form a bag. Taking the
bags at the distinct edge times in order gives a path decomposition, since each
edge is covered at its own time and each vertex occurs consecutively. Isolates
can have separate singleton bags. We seek times for which few intervals cover any point.

For example, give the edges $ab,bc,cd,da$ of a four-cycle times $1,2,3,4$
in that order. Vertex $a$ stays in every bag because its two incident edges
come first and last. The four bags are
\[
  \{a,b\},\qquad \{a,b,c\},\qquad \{a,c,d\},\qquad \{a,d\}.
\]
The largest bag has size three, so the order gives width two.

We first work with degrees four through eight. Appendix~\ref{coreapp} shows why this suffices
for any proposed coefficient greater than $1/9$. The same construction will also
apply to regular graphs of degrees four through fourteen.

\subsection{Local rules pass through covers}\label{quantile}
Work on the universal covering tree of each component, with independent standard
normals at its vertices. For example, root the cover at one lift and take as vertices
the walks starting at its projection which never immediately retrace an edge.
A step in the tree extends a walk or removes its last edge. Each tree vertex projects
to the endpoint of its walk. Lifts of the same vertex are equivalent under a symmetry
preserving projection, as is seen by starting this construction anew at either lift.
The same is true of lifts of the same edge.

\begin{lemma}[Conditional quantiles]\label{transfer}
Suppose each lifted edge has a random real time, defined equivariantly under
covering symmetries from inputs within distance $D$ of the edge.
There are edge times on the graph defined from independent uniforms at its vertices
within the same radius. Their marginal laws are unchanged. At each vertex, the
probability that the closed span intersects a given closed interval is at most the
corresponding probability at a lift.
\end{lemma}
\begin{proof}
Process the vertices of the base in any fixed order. For one vertex condition
on all inputs outside its fiber. Replace each lifted time by the generalized inverse of
its conditional distribution function at the \emph{same} new independent uniform
for this fiber. Integrating out a fiber uses only finitely many inputs for each time.
One may use rational thresholds in defining the inverse, giving measurable functions.
The new times preserve their conditional marginals.
This is the conditional comonotone coupling, applied here one fiber at a
time~\cite[Lemma~2]{sparse-cheung}.
For any finite list of times the conditional probability of simultaneous lower
inequalities becomes the smallest of the marginal probabilities, hence can only increase.
The same holds for simultaneous upper inequalities. Integrate and repeat.

An edge time using no input from a fiber remains unchanged at its step.
Every other time uses only its previous outside inputs and the new uniform.
Equivariance persists because the product law within a fiber is invariant under
covering symmetries. After the last step all inputs are fixed by these symmetries.
The times thus descend to the base, and use only projected input neighborhoods.
The complement of intersection with $[a,b]$ consists of unanimity strictly before $a$
or strictly after $b$. Both probabilities have only increased, using limits for strict
inequalities.
\end{proof}

At fixed degree bound and fixed radius suppose further that each time is selected
from boundedly many local scores with uniformly bounded densities and uniformly
small tails. Suppose that at every threshold the expected number of vertices seeing
incident times on both sides, summed from a lift of each vertex, is at most $c k$.
Then for any $\varepsilon>0$ the base has pathwidth at most $ck+\varepsilon k$ for
all sufficiently large $k$. Indeed partition the line into finitely many intervals
including the tails so that the marginal mass of any incident time in a cell is
uniformly small, say below $\varepsilon/8$. The expected number of spans meeting a
cell exceeds the estimate for a cut at its finite endpoint by at most
$2k\varepsilon/8$, by a union bound, atomlessness and Lemma~\ref{transfer}.
On the base, each indicator depends on uniforms shared with only boundedly many
other indicators. Each sum has variance $O(k)$, so all these sums are simultaneously
within $\varepsilon k/2$ of their expectations with probability tending to one.
This argument includes ties among different edges.

\subsection{A finite rule with free vertices}\label{decode}
At a threshold $t$, each vertex is either free or pinned positive, with the set of
pins growing as $t$ increases. A vertex pays one if both signs occur among its
incident edge signs and its pin, if present. We can drop pins when building the bags.
Use messages in the order $-<0<+$. Start all directed messages at $-$.
The update $\mathcal T$ from $v$ to $u$ returns the unique nonzero sign among
the pin at $v$ and incoming messages other than the one from $u$, if just one
distinct nonzero sign occurs. It returns zero otherwise. The update is increasing
in every input, as one sees by checking the signs already present. The array $x^j$
after $j$ rounds increases in both $t$ and $j$.

A vertex is conflicting if it sees both signs in its \emph{incoming messages} and
pin together. An edge opposes if the two directed messages are opposite nonzero signs.
Define the price
\[
             J(x)=\#\{\text{conflicting vertices}\}
                         -\#\{\text{opposing edges}\}.
\]
On a rooted law this denotes the expected vertex term minus half the expected sum
of incident edge terms. The law is assumed invariant under exchanging the endpoints
in a sum over directed edges. For example one can average over a uniform base vertex
and use its lift.

\begin{lemma}\label{decoder}
For $j\ge1$ there is an increasing choice of edge signs at all thresholds,
using radius at most $3j+2$ beyond the pins, whose cost at each threshold is at most $J(x^j)$.
\end{lemma}
\begin{proof}
Write $x=x^j\le\mathcal T(x)$. Charge each opposing edge to its positive sender.
The sender has a positive pin or another incoming positive sign, since
$\mathcal T(x)$ must still send $+$. Its only incoming negative is on this edge.
It is conflicting and cannot be charged twice. Let $P$ consist of the charged vertices
and all those seeing positives and no negatives. Let $A$ consist of vertices
seeing no positives. The price counts exactly the vertices outside $A\cup P$.
In expectation this uses the directed-edge exchange identity.

Mark a component of the graph induced by $A$ if it contains a simple path of length $2j$.
Make an edge negative if either endpoint belongs to a marked component, positive otherwise.
The set $A$ decreases with time, so any component still marked lies inside a previously
marked component. Thus the signs increase. From any vertex, either there is a path to
distance $2j$ in its component, or the ball of that radius contains the entire component.
This proves the radius bound including the $j$ message rounds.

If $w$ in a marked component has a neighbor $v\in P$, there is a path of length $j$
in the component starting at $w$. Take a shortest path to a witnessing path, then its
longer remaining segment. None of these vertices sees any positive input at round $j$
or at earlier rounds. The initial negative message at distance $j$ thus propagates to
give $x_{wv}=-$. A vertex of $P$ could receive this only by sending $+$ back, contrary
to $w\in A$. So all vertices of $P$ have only positive edges. All vertices in marked
components have only negative edges and no pin. All vertices in unmarked components
of $A$ have only positive edges and no pin. This proves the claim.
\end{proof}

On a covering tree of minimum degree four the local rule is negative before any
local scores are reached and positive after all are reached. For each fixed $j$
it therefore defines real edge times, selected from the local pin times. Use the
value just after the change at a threshold equal to a pin time.

\subsection{Gaussian scores on a tree}\label{wave}
For a root $v$ choose a ray by a uniform first step and uniform subsequent
steps other than immediate reversals. Write $\mu_v$ for the resulting law on ends.
For each vertex $w$ at distance $h\le D$ from $v$, multiply its independent
standard normal by the square root of the probability of reaching $w$ at step $h$.
Sum these terms over the ball and divide by $\sqrt{D+1}$. The resulting score
$X_v$ is standard normal, since each shell contributes equally to the variance.
The Gaussian sweep follows Gaspers~\cite[Section~5]{sparse-gaspers},
who uses decay in a weighted distance on the graph. Here the cutoff is
by number of steps on the cover. The square roots of walk probabilities
come from spectral test vectors~\cite{sparse-st} and the nonbacktracking
construction of Banks and Trevisan~\cite[Section~3.3]{sparse-bt}.
We take all coefficients positive, include the root and use uniform transitions.

For adjacent vertices of degrees $i,j$ put
\[
 \rho_{ij}=\frac{\sqrt{i-1}+\sqrt{j-1}}{\sqrt{ij}},\qquad
 \sigma_{ij}=\sqrt{1-\rho_{ij}^2},\qquad
 \tau_{ij}=\sigma_{ij}\sqrt{\frac i{i-1}}.
\]

In the limit $D\to\infty$ the joint law on every fixed patch is the centered
Gaussian with Gram vectors $\sqrt{d\mu_v/d\mu_o}$ in $L^2(\mu_o)$ for any reference
root $o$. Indeed, moving the root across an edge of degrees $i,j$ multiplies the
vector by $\sqrt{i(j-1)/j}$ on the branch of that edge and $\sqrt{i/(j(i-1))}$
off the branch. These are precisely the ratios for the finite shells away from
the initial and final shells. For a fixed path of length $h$ the ratios multiply
and are constant on the cylinders distinguished by where a ray leaves that path.
Only $O(h+1)$ shells can affect the comparison at the ends. Their mass vanishes
uniformly, establishing the Gram limit.

Given the score $X$ at a vertex of degree $i$, the scores at its neighbors of
degrees $j_l$ have the form
\begin{equation}\label{gstar}
                  X_l=\rho_{i j_l} X+\tau_{i j_l} Z_l ,
\end{equation}
where $Z_1,\ldots,Z_i$ are independent standard normals conditioned on zero sum,
independent of $X$. Indeed the normalized residual vectors are the centered
indicators of distinct branches of the uniform $i$-point space, with correlations
$-1/(i-1)$. In degree $d$ throughout, this gives the regular-tree Gaussian
wave~\cite{sparse-elon} of eigenvalue $2\sqrt{d-1}$. Its approximation
by linear functions of independent labels is also a case of
Cs\'oka et al.~\cite[Theorem~4]{sparse-cghv}.
The two endpoint vectors of an edge span the two half-tree indicators
in coordinates based at an endpoint. After projection off this span, vectors
on opposite sides have disjoint support, since on the far side the density ratio
is constant. Thus the two sides are independent given the two scores.
Likewise, after conditioning on the star scores, different branches are independent.
The conditional law in one branch uses just the root and that neighbor's scores.
These statements are conditional on the underlying degree tree.

Pin a vertex of degree $i$ at $X_v+s_i$, where
\begin{equation}\label{shifts}
   s_i=-(i-5)\frac{1152}{32768}\quad(4\le i\le8).
\end{equation}
For a regular graph we can instead use $s_i=0$. A common time translation has no effect.

\subsection{Bounding the price without stabilizing the signs}\label{partial}
For each oriented edge let $p=(P,-M)$, with $P,M$ the probabilities of positive
and negative messages conditional on the underlying tree and the two endpoint scores.
We use coordinatewise order on these signed coordinates. The set
$P,M\ge0,\ P+M\le1$ is closed under meets and joins.
For the incoming probabilities at a vertex write
\[
          A=\prod(1-P_l),\qquad B=\prod(1-M_l),\qquad
          C=\prod(1-P_l-M_l).
\]
The conditional conflict probability $W$ uses all slots. For the response $\mathcal T$
omit the incoming slot to which we reply and take the conditional expectation of
the indicated expression given the two endpoint scores.
\begin{equation}\label{response}
\begin{array}{c|cc}
     & W & \text{signed response before averaging}\\ \hline
 \text{pinned}&1-B &(B,0)\\
 \text{free}&1-B-A+C &(B-C,C-A)
\end{array}
\end{equation}
For actual rounds this follows from conditional independence. For general
probability tables use these formulas as definitions. The response is increasing
by coupling the input signs in their order.

For an oriented edge $e$ denote its reverse by $\bar e$.
Write $\sum_e$ for the expected sum over edges directed out of the root.
Use the probability price per vertex
\[
          J(p)=\E W-\tfrac12\sum_e(P_e M_{\bar e}+M_e P_{\bar e}).
\]
It equals the earlier expected price on actual rounds.
Let $R$ exchange the two coordinates. Differentiating the three products and the
edge correction, and conditioning on the endpoint scores, gives
\begin{equation}\label{gradient}
                  dJ=-\sum_e dp_e\cdot R(\mathcal T(p)_{\bar e}-p_{\bar e}).
\end{equation}
Thus whenever $p\le q\le\mathcal T(p)$ the price does not increase along the
segment from $p$ to $q$. Every point $u$ on it satisfies $u\le \mathcal T(u)$.
Starting from all negative, full iteration converges increasingly to the least
fixed point $p_*$ by bounded convergence. Any finite succession of these
\emph{partial steps} from the same start gives an upper bound on $J(p_*)$.
Indeed all such steps stay below $p_*$, and continuing by full steps converges to $p_*$.

\begin{proposition}[Finite price bounds]\label{uppercalc}
For every law of a uniformly rooted covering tree with degrees in $[4,8]$
or a limit of such laws, and every threshold, the limiting price satisfies
$J(p_*)\le \upperwidth\,\E\deg(v)/2$ with \eqref{shifts}.
For a regular tree of degree $4$ through $14$ one may replace $\upperwidth$
by $\regwidth$.
\end{proposition}
\begin{proof}
Appendix~\ref{responseapp} reduces the first inequality to functions of two
adjacent stars by pricing the differences between proposed and attainable steps.
Appendix~\ref{numapp} bounds the integrals and covers all thresholds for both
inequalities. The checks are summarized in Section~\ref{replay}.
\end{proof}

\paragraph{One finite choice of the parameters.}
The laws in Proposition~\ref{uppercalc} form a compact family in the topology of
finite neighborhoods, by a diagonal subsequence argument and inclusion of the limits.
They satisfy directed-edge exchange by continuity. Include both infinite thresholds
by compactifying the real line. For fixed $j\ge1$, the normalized expected price
$2J(x^j)/\E\deg(v)$ is continuous jointly in the law and the threshold. It uses
a finite patch with atomless score marginals and has value zero at both infinities.
The prices decrease with $j$ by \eqref{gradient}. For any positive tolerance,
the closed sets where they exceed or equal the claimed bound plus that tolerance
are nested and have empty intersection. Hence some \emph{fixed} $j$ suffices
uniformly. The finite-shell approximations at this $j$ converge uniformly too,
by the uniform Gram limit and the zero probabilities of score equalities with
a fixed threshold. Equivalently take a converging subsequence of any alleged
counterexamples, including their thresholds. This selects a single finite shell
radius. Lemmas~\ref{decoder} and~\ref{transfer} and the simultaneous interval estimate
then give the pathwidth bound, since $k=n\E\deg(v)/2$. The numerical partial
steps at different thresholds need not themselves define a common order.

\paragraph{Completing the degree ranges.}
In Appendix~\ref{coreapp} take $d=8$ and $c=\upperwidth>1/9$.
Putting the path decomposition of the resulting core back into the original
graph pays at most $c$ per edge removed up to a constant. The core has at
most $k+O(1)$ edges, so its lower-order error is still $o(k)$.
This gives the unrestricted bound. In degrees at most two,
pathwidth is at most two. In degree three, Gaspers's bound
$3\arccos(5/6)n/(4\pi)+o(n)$~\cite[Theorem~8.1]{sparse-gaspers} is less than
$.094 k$ for all large orders. For fixed $15\le d<20$ take independent uniform
vertex times, assigning each edge the earlier of its two times. A span covering
a cut has its vertex on the late side and at least one early neighbor. If $z$ is
the late probability, its expected cost per edge is at most
\[
 \frac2d(z-z^{d+1})\le\frac{2}{(d+1)^{1+1/d}}<.104.
\]
The last expression decreases since $d>\log(d+1)$. Apply the same mesh and
bounded-dependence argument. For $d\ge20$ even the bag of all vertices has
size at most $.1 k$. This proves the uniform regular assertion in Theorem~\ref{main}.

\paragraph{Edges between different degrees.}
There is a useful extension of the regular case.
Let $U$ meet all edges
whose endpoints have different degrees. Write $n_d$ for the number of
vertices of degree $d$ in the original graph and $c_d$ for the regular
coefficient in that degree. Then
\[
             \pw(G)\le |U|+\max_{d\ge2} c_d\,d n_d/2+o(k).
\]
Here the maximum can be taken as zero if there is no such class.
Indeed, deleting $U$ leaves disjoint graphs on the original degree classes.
For $d\ge20$ even a single bag costs at most $.1 d n_d/2$.
For $2\le d<20$ complete each nonempty class to a $d$-regular graph with
$O_d(1)$ extra vertices. To see this, join nonadjacent deficient vertices
until the deficient vertices form a clique. They have $O(d^2)$ missing
incidences in all. For each pair use a fresh $K_{d+1}$ with one edge
deleted, joining its two deficient vertices to the pair. Both requests
may be at the same old vertex. If one incidence remains, $d$ is odd.
In a fresh $K_{d+2}$ delete the two edges of a three-vertex path and a
perfect matching on the remaining $d-1$ vertices. Join the middle vertex
of the path to the last request. Restrict the regular decompositions,
concatenate them with the bounded-width pieces for degrees zero and one,
and restore $U$ to every bag. Only finitely many degrees use a lower-order
error, so the estimate is uniform. In particular
$|U|=o(k)$ suffices for the bound $\regwidth\,k+o(k)$.

\section{Verification}\label{replay}
Download \href{https://raw.githubusercontent.com/counthom/graph-width/b4257f005c5d36ee099360d12cf4c54574651889/checks/sparse-width-certificates.zip}{\texttt{sparse-width-certificates.zip}}
to check Propositions~\ref{exclusion} and~\ref{uppercalc}. The
\href{https://github.com/counthom/graph-width/blob/b4257f005c5d36ee099360d12cf4c54574651889/sparse-graph-width.pdf}{original PDF} carries the same archive. After extraction, run
\begin{center}\verb|python3 verify.py|\end{center}
in the extracted directory. This uses Python 3.10 or later with its standard library and a
C++20 compiler supporting 128-bit integers. We used GCC on x86-64.
The programs require assertions, round-to-nearest IEEE binary64 with gradual
underflow, correctly rounded basic operations and square root, and no
contraction or unsafe math optimizations. The driver sets the compilation flags.
The option \verb|--only| followed by \verb|lower|, \verb|regular| or
\verb|mixed| selects one calculation. The quicker \verb|--check-tables|
checks the parameters and coverage and recomputes the mixed interpolation
bounds from the supplied endpoint estimates. A full verification also
recomputes the underlying integrals and can take many hours.
Appendices~\ref{priceapp}, \ref{sectorapp} and~\ref{numapp} describe how
the arithmetic is bounded.

\paragraph{Lower bound.}
The program \texttt{five.cpp}, compiled with \verb|-DREMAINDER|, first bounds
the two-part rate through $L=.18$ by $-.03537$.
It constructs both subdivision trees for $H=\guardheight$ from their initial
boxes. These are counts from a replay.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
 & Four variables & Remaining region\\
\midrule
All nodes & $63\,651$ & $135\,895$\\
Infeasible leaves & $2\,193$ & $811$\\
Excluded by a count & $29\,558$ & $15\,278$\\
Transferred to \eqref{narrow} & $75$ & \\
Excluded by the spectral inequality & & $51\,859$\\
\bottomrule
\end{tabular}
\end{center}
Each split covers both closed halves. The sum of the leaf counts in each
column is half the node count rounded up. The second tree covers the full
region required by the first, so the two successful cover reports prove
Proposition~\ref{exclusion}. A failed attempt at a particular test can
trigger further subdivision. The program fails if a leaf is left undecided.
The resulting coefficient is $2H/5=\lowerwidth$.

\paragraph{Mixed degrees.}
The 126 finite records in \texttt{mixed/cover.json} specify 142
comparison rules. Sixteen records combine two rules each. A record
gives an interval in units of $1/32768$ and bounds on the price at its
ends. We can use any closed subinterval of it. The list of triples
$(l,h,r)$ in the file assigns the piece $[l,h]/32768$ to record $r$,
numbered from one. The 129 consecutive pieces cover $[-24576,17408]/32768$.
\begin{center}
\begin{tabular}{@{}lrl@{}}
\toprule
Region in units of $1/32768$ & Upper price per edge & Verification\\
\midrule
Left tail & $0.114$ & Appendix~\ref{tails}\\
$[-1920,-1856]$ & $\upperwidth$ & Record 26\\
Remaining 128 pieces & $0.11428722$ & Appendix~\ref{chords}\\
Right tail & $0.09422081$ & Record 127\\
\bottomrule
\end{tabular}
\end{center}
The full check constructs the tables from the rule parameters, integrates
the charges and verifies \eqref{incidencebound}. The files
\texttt{mixed/prices.json} and \texttt{mixed/certificate.py} give the
integer prices and their checks. For single rules without stored prices
the program constructs the prices directly. The quick check uses the
listed endpoint bounds and recomputes the maxima of the quadratic
upper bounds. Record 26 can be checked in isolation with
\verb|python3 verify.py --mixed-row 26|.

\paragraph{Regular degrees.}
In \texttt{free/cover.json} the fourth and fifth parameters give the endpoints
in units of $1/4096$. For each degree the rows cover the interval from $-7/8$
through the start of the right tail, followed by a row for that tail. Here are
the results of \texttt{free/value.cpp}, including the tail rows.
\begin{center}
\begin{tabular}{@{}rrr@{\qquad\qquad}rrr@{}}
\toprule
Degree & Rows & Largest bound & Degree & Rows & Largest bound\\
\midrule
4 & 16 & $0.10813482$ & 10 & 31 & $0.10182347$\\
5 & 20 & $0.10931490$ & 11 & 31 & $0.09811008$\\
6 & 22 & $0.10934055$ & 12 & 31 & $0.09451365$\\
7 & 19 & $\regwidth$  & 13 & 36 & $0.09120192$\\
8 & 26 & $0.10926857$ & 14 & 36 & $0.08821512$\\
9 & 25 & $0.10564993$ & & &\\
\bottomrule
\end{tabular}
\end{center}
The left-tail bound $.4/d$ is smaller in each degree $d$.
This completes the checks for Proposition~\ref{uppercalc}. In particular
the extremal treewidth per edge within degree five lies asymptotically
between $\lowerwidth$ and $.10931490$. The table leaves open which degree has the largest true extremal value.

\paragraph{What remains open.}
The interval for the unrestricted treewidth coefficient has length
$.01166743$. There are losses on both sides. A limiting table that passes the
counting, forest and spectral tests need not arise from a tree decomposition.
Conversely, an upper bound on the cost of the edge order in Section~\ref{ordering}
can exceed the minimum pathwidth, even if the cost of that particular order
is estimated exactly. Closing the gap would determine the leading limsup for
the dimension needed to count matchings. The question whether that limsup
is a limit is separate.

\clearpage
\appendix
\section{Forests forced by improving moves}\label{forestapp}
This appendix justifies the second test in Section~\ref{tests}. The extra information
comes from changes whose size can grow with the graph. A tree as a local limit already
rules out bounded cycles through a typical vertex. The stronger conclusion here is
that two specified subgraphs have sublinear \emph{cycle rank}, the number of edges
minus the number of vertices plus the number of components.

\subsection{A uniform property of the pairing}\label{detour}
Fix $d,\epsilon,\kappa>0$ with $d$ an integer, and positive integers $a,b$.
Consider a uniform pairing at $n$ vertices of degrees at most $d$. For a spanning
subgraph $H'$ let $N_{H'}^a[W]$ be the vertices at distance at most $a$ from $W$
in the whole of $H'$.

\begin{lemma}\label{detourlem}
With probability tending to one the following holds simultaneously
for every spanning subgraph $H'$ leaving at least $\kappa n$ ports unused
and every vertex set $D$. Suppose $H'-D$ contains a subgraph with at least
$\epsilon n$ more edges than vertices. Then $H'-D$ contains a connected subgraph
on a set $W$ of $O_{\epsilon,d}(\log n)$ vertices with strictly more edges than vertices
such that, for $U=N_{H'}^a[W]$,
\begin{itemize}
\item no simple path of length at most $b$ with both endpoints in $U$ uses an edge outside $H'$,
\item no cycle of length at most $b$ through $U$ uses an edge outside $H'$.
\end{itemize}
\end{lemma}
\begin{proof}
First, whenever excess $\epsilon n/2$ remains, a connected positive-excess
subgraph of order $O_{\epsilon,d}(\log n)$ exists. We recall the entropy argument
for the irregular Moore bound~\cite{sparse-babu}, with an extra cycle required here.
Peel vertices of degree below two. Excess cannot decrease. Start with a uniform
oriented edge and take a uniform nonbacktracking walk. The current oriented edge
stays uniform, as is seen by summing over the possible predecessors.
A positive fraction of the ports lie at vertices of degree at least three, so the
expected log number of forward choices at every step is bounded below by a
positive constant depending only on $\epsilon,d$. Over $c\log n$ steps, for
$c$ large enough, the entropy conditional on the starting edge exceeds $\log(4n)$.
Some starting edge therefore has over $4n$ walks. In a connected graph with
at most one cycle, a nonbacktracking walk of prescribed start, endpoint and
length has at most three possibilities, the two orientations around the cycle
and the path avoiding it. Thus the union has at least two edges outside a shortest
path tree from the start. Keep those edges and the tree paths to their endpoints.
This works also for loops and parallel edges with the port convention.

Fix the set of ports used in $H'$ and fix $D$, at most $2^{(d+1)n}$ choices.
Condition on those ports being paired among themselves and reveal their entire
pairing. The remaining pairing is uniform. Given this revelation, select the
small connected subgraph deterministically. If the lemma fails, record a violating
path or cycle by a starting vertex in $U$, its length, and port numbers of successive
departures. This gives $O(\log n)$ choices, with constants allowed to depend on
all fixed parameters. Reveal just the matches traversed. For the next selection
exclude, in addition to $D$, all vertices within distance $a+b$ in $H'$ of
the endpoints of every newly revealed edge outside $H'$. The exclusions
are reconstructible. Each step removes only boundedly many vertices, costs
bounded excess, and reveals boundedly many pairs. For some $c_0>0$ the procedure
can continue for $\lfloor c_0n\rfloor$ steps retaining excess at least
$\epsilon n/2$ and at least $\kappa n/2$ unrevealed ports. The new choices of $W$
are still candidates for the original $D$.

At each step at least one match must be fresh. Otherwise the first edge outside
$H'$ was previously known and reachable from the new $W$ by a walk of length
at most $a+b$ in $H'$, contrary to the exclusions. For a fixed record guess
the last fresh departure, at most $b$ choices. Just before revealing its match,
the mate must lie within distance $b$ of the current $U$ in the already revealed
graph. The rest of the path or cycle uses only known edges and does not traverse
this fresh edge again. There are $O(\log n)$ such vertices and the fresh mate is
uniform over the remaining choices. Summing over the possible records, the
failure probability is bounded by
\[
           2^{(d+1)n}\big(C\log^2(n)/n\big)^{\lfloor c_0 n\rfloor}=o(1).
\]
The conditional bound was uniform in the revealed pairing of $H'$, so there
is no additional sum over its outcomes.
\end{proof}

\subsection{Changing a small subgraph}\label{attack}
For fixed $i\ne j$ let $H_{i\mid j}$ be the subdivided graph in the forest test.
Call an exterior vertex supplying a subdivided edge \emph{critical}. Only the
two edges to its $A_i$ neighbors are used. A parent edge is directed from the
vertex with a unique sender to that sender. We call the former vertex a child.
In the finite approximations retain only edges with consistent endpoint
types and all the requisite contacts. There are at most $2n$ edges, since each
parent edge charges a different fixed vertex and each two-edge path a different
exterior vertex. At least $n$ ports are unused.

\begin{lemma}\label{noexcess}
Along a sequence as in Section~\ref{typical} satisfying Lemma~\ref{detourlem} for
all fixed parameters as needed, the cycle rank of $H_{i\mid j}$ is $o(n)$.
\end{lemma}
\begin{proof}
We first give the local facts on the limiting tree. Each child has only finitely
many descendants almost surely. To see this, cut its edge to its parent. There
are no nonzero messages entering the child from its other neighbors. With the
parent given symbol $j$, the unique cheapest choice for the child is $j$,
since guarding costs an extra unit. An optimal finite change attaining this
minimum must make the same choice at every child of this vertex, and so on.
All these vertices originally have label $i$, proving finiteness.

We need two operations at exterior vertices next to $A_i$. In the following
account the selected fixed neighbors are charged separately.
\begin{enumerate}
\item Such an exterior vertex is already a guard or is an $X_i$ labeled $i$.
In the latter case guard it at net cost zero by adjusting its marked branch.
Indeed the incoming message there is some $k\ne i$. Its base cost is $-1$,
since the unchanged branch is optimal under label $i$ and accepting $i$ costs
one above the base. This adjustment is attained with finite support.
\item At a critical exterior vertex put label $j$ after its two fixed neighbors
of type $i$ have become guards or received $j$. This saves one unit.
At a $C$ the vertex was a guard and all remaining fixed contacts have type $j$.
At an $X_i$ the marked branch sends $j$ and can attain its base cost with $j$
at the vertex. This base is zero if the old vertex was guarded and $-1$ if
it had label $i$. All remaining branches with zero message accommodate $j$
at zero cost. Indeed, with the old vertex label each unchanged branch was optimal,
as an improvement there would improve the whole labeling.
\end{enumerate}
Neither operation needs to disturb a fixed vertex inside an adjusted branch.
For the second operation, guarding the exterior vertex instead while making all
the branch adjustments gives a zero-cost move on the original tree. The first
operation already has zero cost. A fixed vertex cannot change under either
zero-cost move by its unique minimizing root choice. Any disconnected part of
the changes away from the specified endpoint can be dropped, since it is an
admissible move by itself, and each component of a zero-cost move must have
cost zero. Thus adjustments away from that endpoint run only through nonfixed
vertices. Every edge of $H_{i\mid j}$ has a fixed endpoint.

Suppose the cycle rank were at least $\eta n$ along a subsequence with $\eta>0$.
There are $o(n)$ cyclic components, since fixed-radius neighborhoods converge
to trees and there are at most $n/k$ components of size exceeding $k$. The union
of the cyclic components therefore has positive linear excess.
Fix a cutoff $K$ on the number of vertices in a child's descendant tree,
including itself, and a radius $B$ for the branch adjustments. Exclude from
the choice of the small subgraph any starting child whose tree is larger,
or whose tree, its members' labels and their exterior neighbors fail the
local checks just described. Require witnesses of the first operation of
radius at most $B$ at the necessary exterior neighbors of these members,
and witnesses of the second operation at any selected critical vertex.
Check consistency of the local types, the labels and boundary contacts,
including tree neighborhoods for each fixed test. Exclude also a neighborhood
of the exceptional set in Lemma~\ref{winner} large enough to keep all changes
away from it.

The excluded density can be made arbitrarily small. First choose $K$ using
finiteness at a starting child. For that fixed $K$ take $B$ sufficiently large,
using the finitely many witness tests in the required neighborhoods of each
starting vertex. This does not require the size cutoff $K$ to hold throughout
a ball of radius $K$. With both cutoffs fixed, the tests transfer by local
convergence and the enlarged exceptional set still has density tending to zero.
Use the finite approximations of Section~\ref{tests}, which converge jointly
with the labels on every fixed neighborhood. By bounded degree a positive
linear excess remains after the exclusions.

Apply Lemma~\ref{detourlem} with $a=K+4$, $b=2B+8$. Prune dangling edges
from the chosen positive-excess subgraph. Every remaining critical vertex now
has both edges present. Suppress these vertices, retaining the corresponding
critical edges. The number of selected parent and critical edges exceeds the
number of remaining fixed vertices, say $|V_0|$. Enlarge $V_0$ to $V_1$ by
including all descendants of each member that has a parent. Each added vertex
supplies a new parent edge with both ends present. Recolor every child with
both ends of its parent edge in $V_1$ to $j$ and guard the other members of
$V_1$. A recolored child has only its parent and its own children as fixed
neighbors, all in $V_1$. Perform the second operation on the selected critical
vertices and the first, as necessary, on the other exterior neighbors of
recolored children.

For compatibility, the fixed vertices in $V_1$, the selected exterior vertices
and all their immediate $H_{i\mid j}$ neighbors are in $U$ of Lemma~\ref{detourlem}.
An adjustment leaving these vertices starts along an edge outside $H_{i\mid j}$.
For an exterior neighbor reached directly by a noncritical edge, count that
edge as the start of the adjustment. The remaining paths of changed nonfixed
vertices use only edges outside $H_{i\mid j}$. If two such adjustments from
distinct starting vertices met or had adjacent changed vertices, they would give
a forbidden short path. A return or interaction between branches from the same
vertex gives a forbidden short cycle. A changed vertex on an excursion cannot
touch another recolored child via a critical edge, since it would itself then be
in $U$. Direct critical contacts are consistent by construction. Unchanged
boundary vertices are covered by the individual witnesses.

The fixed vertices cost at most $|V_1|$ minus the number of internal parent
edges, since each of those edges saves a distinct child. Each selected critical
edge saves another unit. The strict excess proves an improvement on
$O_{\eta,d,K,B}(\log n)$ vertices, away from the exceptional set. This contradicts
Lemma~\ref{winner}.
\end{proof}

\subsection{Counting pairings close to a forest}\label{countforests}
Keep the star words fixed. The $i0$ ports match the $0i$ ports by a uniform
bijection independent of every other match class. Call the former sockets
and the latter plugs. A vertex with $k$ sockets and $p$ plugs has type $(k,p)$.
For the test $i\mid j$ the list is as follows.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Source & Type\\
\midrule
Fixed vertex with $h\ge2$ mutual contacts & $(5-h,0)$\\
Fixed vertex with a unique sender & $(4,1)$\\
Critical exterior vertex & $(0,2)$\\
Each other exterior plug individually & $(0,1)$\\
\bottomrule
\end{tabular}
\end{center}
Splitting the last plugs into separate leaves adds only pendant edges.
Thus Lemma~\ref{noexcess} applies to this pairing. Let $n_{kp}$ be the limiting
number of vertices of each type divided by the original $n$, and
$\Lambda=\sum k n_{kp}=\sum p n_{kp}$.

\begin{lemma}\label{forestcount}
For every $\lambda\ge0$, the upper log probability per original vertex
that $o(n)$ edge deletions suffice to obtain a forest is at most
\begin{equation}\label{forestcor}
  \max_{\substack{x+y=\lambda\\x,y\ge0}}
       \left\{\sum_{k,p} n_{kp}\log(1+x k+y p)-\Lambda\log(1+\lambda)\right\}.
\end{equation}
The statement holds for every sequence of sublinear deletion allowances.
\end{lemma}
\begin{proof}
First consider forests without deletions. If the total density of positive-degree
vertices is below $\Lambda$, a forest is impossible. Otherwise we may perturb
the type list by adjoining a small density of isolated one-edge trees and stars
using types $(3,0),(0,2)$ and suitable leaves. For this perturbation require the
new ports to be matched internally in these forms, allowing arbitrary matches
of each specified class to its leaves. The log cost per $n$ tends to zero with
the perturbation, by the binomial cost of separation and Stirling's formula
on the new classes. The expression at fixed $\lambda$ is continuous in the
frequencies. Thus we may assume positive densities of both leaf types,
$(3,0)$ and $(0,2)$, and strictly more positive-degree vertices than edges.

Minimize \eqref{forestcor} over $\lambda$. Its value tends to infinity by taking
$x=y=\lambda/2$ at infinity. If its minimum is zero the bound follows from
probability at most one. Otherwise there is a positive minimizer.
The split there is unique by strict concavity and has both entries positive.
Indeed the derivative along $x+y=\lambda$ is
$\sum(k-p)n_{kp}/(1+xk+yp)$. At $x=0$ it is positive and at $y=0$ it is
negative, as seen by multiplying by $1+\lambda$ and subtracting
$\sum(k-p)n_{kp}=0$ using the listed types.
Both partial derivatives of the objective with $\lambda=x+y$ therefore vanish.
Write
\[
 m_{kp}=\frac{n_{kp}}{1+x k+y p},\quad
 \widehat\Lambda=\sum k m_{kp}=\sum p m_{kp}=\frac{\Lambda}{1+\lambda}.
\]
Putting $M=\sum kp\,m_{kp}$, $K=\sum k(k-1)m_{kp}$,
$P=\sum p(p-1)m_{kp}$ gives
$xK+yM=y\widehat\Lambda$ and $xM+yP=x\widehat\Lambda$.

For completeness we enumerate these forests. Set $u=\sqrt{\widehat\Lambda}$,
$t_{kp}=m_{kp}/u^{k+p}$. Use exponential variables for vertices of each type
and distinguish their ports. The series for a tree hanging from a socket or
plug, evaluated at these variables, satisfy
\[
 U=\sum p t_{kp}U^k V^{p-1},\qquad V=\sum k t_{kp}U^{k-1}V^p .
\]
Omit terms with zero prefactor. The factors $p,k$ choose the port at the
first vertex. Iteration from zero counts finite trees. The point $(u,u)$
is a solution and its Jacobian is
$\left(\begin{smallmatrix}M&P\\K&M\end{smallmatrix}\right)/\widehat\Lambda$,
with positive eigenvector $(x,y)$ at eigenvalue one.
The minimal solution equals $(u,u)$. Otherwise the nonzero difference vector
is nonnegative and bounded by the Jacobian times itself, with strict inequality
in some coordinate by irreducibility and the quadratic term from $(3,0)$.
Multiplying by the positive left eigenvector gives a contradiction.

The unrooted tree series has value
$T=\sum t_{kp}U^k V^p-UV=\sum m_{kp}-\widehat\Lambda$.
Indeed vertex rooting counts a tree once per vertex and edge rooting once per
edge, and their difference counts it once. Weight vertices by $n t_{kp}$ and
edges by $1/n$. The forest series is then $\exp(nT)$ by expansion over the
unordered collection of tree components. Positivity bounds the number of forests
with the specified counts by
\[
       \exp(nT)\,n^{n\Lambda}\prod_{k,p}
         \frac{(n n_{kp})!}{(n t_{kp})^{n n_{kp}}}.
\]
Here one can use the actual perturbed finite frequencies throughout and omit
absent types. Divide by $(n\Lambda)!$ and apply Stirling. The resulting log rate is at most
\[
 T+\sum n_{kp}\big(\log(n_{kp}/t_{kp})-1\big)-\Lambda\log\Lambda+\Lambda
  =\sum n_{kp}\log(1+x k+y p)-\Lambda\log(1+\lambda).
\]
At the minimizer this implies the assertion at any fixed $\lambda$.
Pass to the limit at that fixed parameter and then remove the perturbation.

For sublinear deletions choose the two sets of deleted ports in $\exp(o(n))$
ways. Conditional on their being matched together, the rest is a uniform
bijection. Split the remaining ports at affected vertices into separate leaves.
This preserves acyclicity and changes only $o(n)$ types. The same argument
absorbs vanishingly many erroneous star words by first splitting their ports.
\end{proof}

For the two tests $1\mid2$ and $2\mid1$ the random bijections are independent
conditional on the words. Thus \eqref{unordered} plus the two corrections
\eqref{forestcor}, each maximized over its own split, must be nonnegative
for any realized limit table. More explicitly, for each fixed negative tolerance
one excludes all tables whose corrected exponent is below that tolerance by
the first moment and the polynomial number of tables. The sublinear allowances
may be handled by first fixing a small positive deletion fraction and then
sending it to zero. The choice of deleted ports costs a log rate tending to zero,
and the change in \eqref{forestcor} is uniform at fixed $\lambda$ by continuity.
This gives the diagonal high-probability statement used in Section~\ref{tests}.

\section{Reducing the count to four variables}\label{priceapp}
Put $A=\sum_i a_i$, $O=1-A$. Let $r_i$ be the fraction of all ports which are at
fixed vertices of type $i$ and lead to exterior vertices. Then $R=O-\sum_i r_i$.
The box variables are $a_1,a_2,a_3,R$. We derive an upper bound on a nonnegative
rate for each box. The two available tests are
\begin{itemize}
\item the convex combination of the marked and erased versions of \eqref{unordered},
with weight $w\in[0,1]$ on the marked version, or
\item the marked version with both forest corrections. In this case $w=1$.
\end{itemize}
For the latter use a common $\lambda\ge0$ in \eqref{forestcor}, with separate
splits $x_i+y_i=\lambda$ for $i=1,2$. Always take $\lambda_3=x_3=y_3=0$.
In the first test all forest parameters are zero.

\subsection{Fixed words}\label{fixed}
Consider one fixed type, omitting its subscript. Use $a,r$ for its vertex and
exterior port masses and $e$ for the mass with a unique sender. A port has mutual
state $ii$ with mass $p=a-r-2e/5$, and each of $i0,0i$ has mass $b=r+e/5$.
Indeed a vertex with a unique sender uses one plug and all the remaining
nonmutual fixed ports are sockets. The other fixed vertices have at least two
mutual contacts. Thus $5p\ge2(a-e)$ and
\begin{equation}\label{simplemass}
               0\le e\le 5r/3,\qquad 0\le r\le 3a/5.
\end{equation}
To verify the first inequality on $e$, use instead the upper bound
$5p\le 5(a-e)$ and substitute $p$. The lower bound on $p$ gives
$5r\le3a$. There are $5r+e$ sockets per original vertex.

Give each matching plug the denominator $1+\lambda$ of \eqref{forestcor}.
A fixed word with $h\ge2$ mutual contacts then has weight $W_h=1+(5-h)x$,
and a unique-contact word has weight $Y=1+3x/(1+\lambda)$.
An exterior plug contributes $(1+y)/(1+\lambda)$, with an additional factor
$\beta=(1+2y)/(1+y)^2$ at a critical exterior vertex having two such plugs.
The fixed part of the rate, including the pairing terms for $ii,i0,0i$,
is at most the maximum over $e$ of
\begin{equation}\label{elimfixed}
\begin{aligned}
 &-e\log(e/(5Y))-(a-e)\log(a-e)
       +\inf_{z>0}\{(a-e)\log P(z)-5p\log z\}\\
 &\hspace{35mm}+\tfrac52p\log p+5b\log b,\qquad
             P(z)=\sum_{h=2}^5 \binom5hW_h z^h .
\end{aligned}
\end{equation}
For fixed $e$ this follows by assigning product weight $z$ to each mutual
port and maximizing the remaining word entropy. Equality uses probabilities
proportional to the displayed summands of $P$. The factor 5 at a unique
contact counts its possible positions.

Here are explicit formulas for this maximum $K(a,r)$. Define
\[
\begin{aligned}
 V&=P'(z)/(5z)=4(1+3x)+6(1+2x)z+4(1+x)z^2+z^3,\\
 W&=P(z)/z^2-V=6(1+3x)+4(1+2x)z+(1+x)z^2,\\
 C_0&=V-4Y,\qquad M=C_0V+W(V+Y),\\
 g&=C_0V/M,\qquad h=W(V-Y)/M,\qquad
 B=V(g/z^2)^{3/2},\qquad U=\sqrt{ag}\,zW/C_0 .
\end{aligned}
\]
For $0<r<3a/5$ take $z$ with $h=r/a$. Then
\begin{equation}\label{fixedvalue}
        K=a\log(a^{3/2}B)+5r\log U,\qquad K_r=5/2+5\log U .
\end{equation}
In fact the minimizing $z$ in \eqref{elimfixed} satisfies
$zP'/P=5p/(a-e)$. The right side increases with $e$, and the left side
increases with $z$ since its derivative in $\log z$ is a variance.
At the optimizing $z$, differentiation in $e$ gives $\log(5bY/(eV))$,
decreasing from positive to negative as $e$ goes from zero to $5r/3$.
Solving gives $p/a=g$, $b/a=WV/M$ and $e/a=5WY/M$. Substituting these
relations, with $U=bz/\sqrt p$, proves the value. Differentiating before
substitution gives $K_r$.

For clarity, $C_0/W$ is increasing and $zW/C_0$ is nondecreasing by
comparing the ratios of corresponding coefficients in ascending order
(the derivative of a quotient pairs each two indices).
Thus $g$ increases, $U$ increases from zero to $(1+x)\sqrt a$ and $e/a$ decreases.
Also $3-5h=(1-e/a)(zP'/P-2)$ increases from zero to three.
This proves existence and uniqueness of the odds and concavity in $r$.
Endpoint values follow by continuity, or by fixing the forced contact counts
in \eqref{elimfixed}.

For any price $t>0$ define
\[
    J(a;t)=\max_{0\le r\le3a/5}\big\{K(a,r)-(5/2+5\log t)r\big\},
                 \qquad J(0;t)=0.
\]
This is convex in $a$, since for each fixed ratio $r/a$ the expression
is a positive multiple of $a\log a$ plus a linear function.
For $t\ge(1+x)\sqrt a$, $J=\tfrac32 a\log a$. Otherwise the optimum is
at $U=t$. The tangent at \emph{any} trial odds gives
\begin{equation}\label{tangent}
 J(a;t)\le a\left(\tfrac32\log a+\log B-\tfrac52h+
                        \tfrac32\max\{0,\log(U^2/t^2)\}\right),
\end{equation}
since the last term before maximizing over $h'\in[0,3/5]$ is
$(5/2)h'\log(U^2/t^2)$. In the unweighted case one may use $l=1/(1+z)$,
including $l=0$ by continuity, and
\begin{equation}\label{plainfixed}
 S=1+l+l^2+l^3,\quad h=\frac{l+l^2+l^3}{S+l^4},\quad
 U^2/a=\frac{(1-l)S}{S+l^4},\quad B=\frac{S(U^2/a)^{3/2}}{(1-l)^3}.
\end{equation}

\subsection{Exterior words}\label{exterior}
Give an exterior port seeing $A_i$ price $t_i>0$ and every remaining exterior
port price $c>0$. These remaining ports form the pool of mass $R$.
Let $v^2$ be the unmarked fraction of this pool, and $u_{ij}=u_{ji}$ the
fraction in each oriented marked state $ij$, so $\sum_{i<j}u_{ij}=(1-v^2)/2$.
If $R=0$ use $v=1$. Put
\[
 z_i=t_i\frac{1+y_i}{1+\lambda_i},\quad u=cv^w,\qquad
 b_{ij}=\begin{cases}\beta_i&\{i,j\}=\{1,2\},\\1&\text{otherwise}.\end{cases}
\]
With a further price $\eta>0$ per half guard, an upper bound on the sum of
exterior word weights is $G=Z_*+\eta X_*+\eta^2 C_*$, where
\begin{align*}
 C_*={}&\sum_{i<j} z_i^2 z_j^2\left[30u b_{ij}b_{ji}
                     +10(z_i b_{ji}+z_j b_{ij})\right]\\
    &+z_1 z_2 z_3\left[60u^2+60u\sum_i z_i+20\sum_i z_i^2+30\sum_{i<j}z_i z_j\right],\\
 F_{i\mid j}={}&c z_i^2\left[5 z_i^2+10\cdot 2^w z_i u+10\cdot3^w b_{ij}u^2\right],\\
 X_*={}&\left(\sum_i F_i\right)^{1-w}
         \left[2(1-v^2)\sum_{i<j}F_{i\mid j} F_{j\mid i}\right]^{w/2},\\
 Z_*={}&c^5\left[v^3(10-9v^2)\right]^w .
\end{align*}
Here $F_i$ uses $b_{ij}=1$. Use $z^0=1$, including for $z=0$.

To check the formulas, start with the erased words, in which the fixed
contacts still distinguish $C,X_i,Z$. These words may have several markings.
Give unmarked pool ports the factor $v$ and oriented marks factors $d_{ij}$
with $d_{ij}d_{ji}=u_{ij}$. By reversal the sum of the log factors per vertex is
\[
       \tfrac52R\left(v^2\log v^2+2\sum_{i<j}u_{ij}\log u_{ij}\right).
\]
This exactly accounts for the change in pairing rate on restoring the marks.
The conditional entropy of the marking, given an erased word, and these extra
log factors both have coefficient $w$. Thus one can first sum the marking
weights and then raise the sum to $w$, using the entropy inequality
$\HH(p)+\sum p_i\log t_i\le\log\sum t_i$ for probability vectors.
Forest factors depending on the marking occur only with $w=1$.

The $C$ expression counts two- and three-kind fixed contacts by multinomial
coefficients. The all-pool word permits no mark or two ordered opposite marks,
giving $v^5+20v^3\sum_{i<j}u_{ij}$ before the power.
For $X_i$ mark one of one to three pool positions, giving the factors
$1,2^w,3^w$. With no forest corrections, H\"older bounds
$\sum_i F_i(\sum_{j\ne i}d_{ij})^w$ by
$(\sum_i F_i)^{1-w}(\sum_{i\ne j}F_i d_{ij})^w$.
In the forest case the last sum uses $F_{i\mid j}$. Choose
$d_{ij}=\sqrt{u_{ij}F_{j\mid i}/F_{i\mid j}}$ and apply Cauchy--Schwarz to
$\sum_{i<j}2\sqrt{u_{ij}F_{i\mid j}F_{j\mid i}}$. This proves the claimed $X_*$
in both cases. Unused states can be omitted or obtained by continuity.

Apply the entropy inequality once more to the exterior words of total mass $O$.
Subtract the log prices $5\sum_i r_i\log t_i+5R\log c+2s\log\eta$, keeping the
erased pool pairing term $(5/2)R\log R$. By \eqref{fixedvalue} and the definition
of $J$, the rate at that split is at most
\begin{equation}\label{firstbound}
 \sum_i J(a_i;t_i)+\tfrac52(O-R)+\tfrac52R\log(R/c^2)
      +O\log(G/O)-2s\log\eta .
\end{equation}
The extra $(5/2)(O-R)$ is $(5/2)\sum_i r_i$.
The forest test requires the maximum over splits.

\subsection{The four-dimensional cover}\label{firstcover}
The first stage starts with $[0,1]\times[0,1/2]^2\times[0,1]$ in the order
$a_1,a_2,a_3,R$. Reject infeasible boxes using the order and
\[
 \begin{gathered}
 L\le A\le 1-L,\qquad 5(A+R)+3L\le5,\qquad 8A+5R\ge5,\\
 5(A+R)+8H\ge5,\qquad 5(A+R)+4L\le5+3a_3 .
 \end{gathered}
\]
Indeed $3s\le5\sum_i r_i\le3A$ by counting fixed contacts and \eqref{simplemass}.
Each $C$ has at most five such contacts and every $X$ at most four, whence
$5\sum_i r_i\le8s$. Only $C$ words seeing all three kinds can have fewer
than four fixed contacts among $C$ words, so $5\sum_i r_i\ge4s-5r_3\ge4s-3a_3$.
Fixed vertices are never guards.

Take a trial $v_0\in(0,1)$. In $X_*$ take the upper tangent of the concave function
$S^{1-w}P^{w/2}$ in its two nonnegative arguments at their values at $v_0$.
In $Z_*$ take the tangent in the argument of the $w$th power.
In the remaining terms, extract integer powers of $v$ and bound fractional powers
by their tangents at $v_0$. These substitutions multiply nonnegative factors,
possibly including $1-v^2$. The negative term of degree five from $Z_*$ needs no
such substitution. The resulting polynomial has degree at most six.
On either interval with endpoints $0,v_0,1$ use the largest Bernstein coefficient
after affine rescaling to $[0,1]$. This is an upper bound because the basis
$\binom6j x^j(1-x)^{6-j}$ is nonnegative and sums to one.
For coefficients $p_l$ in the power basis on $[0,1]$ the Bernstein coefficient
of index $j$ is $\sum_{l\le j}p_l\binom jl/\binom6l$.

At the resulting upper value of $G$, the terms $5O/2+O\log(G/O)$ are bounded
by $o+q O$ for any $o>0$, with $q=3/2+\log(G/o)$.
Thus maximize $J(a_i;t_i)-q a_i$ and $(5/2)(R\log(R/c^2)-R)$ separately
at the endpoints of each interval, by convexity. Take the endpoint of $[L,H]$
given by the sign of $\log\eta$, optionally using $s\le O$. Trial odds,
weights and tangents need no guarantee of optimality.

In the forest test take a grid for each split while keeping $\lambda$ fixed.
For the actual frequencies, the negative second derivative of the correction
in $x_i$ on $[l,l+h]$ is bounded above by
\[
        \frac{16 a_i}{(1+4l)^2}+10r_i
               \le \frac{16 a_i}{(1+4l)^2}+8a_i.
\]
Indeed the fixed term has $|k-p|/(1+x_i k+y_i p)\le4/(1+4l)$,
and exterior vertices have at most two plugs with $5r_i$ plugs in total.
Linear interpolation on the interval can therefore underestimate the correction
by at most $a_i h^2(2/(1+4l)^2+1)$. Add the two such errors to the largest
of the four corner bounds. This argument precedes optimization over frequencies,
so \emph{different} prices may be used at every corner. The implemented subdivisions
use $\lambda$ in multiples of $1/256$ and split coordinates in multiples of
$\lambda/1024$. Each box is either excluded by the preceding estimates, transferred
only if contained in \eqref{narrow} with the ordering understood, or bisected into
two closed subboxes. The resulting cover proves the first assertion of
Proposition~\ref{exclusion}.

\section{Entropy and the adjacency spectrum}\label{spectralapp}
We prove the spectral test used inside \eqref{narrow}.
The idea is to start with a function of one directed message pair and cancel its
error under an operator on oriented edges, one radius at a time.
If $E$ in \eqref{rate} is small, the total dependence among the newly exposed
branches is small. Coupling their sums to Gaussians then makes the cancellation
accurate. A spectral gap prevents the error from becoming too small.
All estimates here are on the limiting labeled tree. We write $d=5$ and $r=d-1=4$.

\subsection{Orthogonal projections and a spectral gap}\label{opgap}
Use square-integrable functions of a rooted tree and a uniformly chosen incident
port $i$. Let $P_0$ average over $i$ at fixed rooted tree, $D=dP_0-I$ sum
over all other ports, and $J$ reverse the distinguished edge. In this appendix
$J$ always denotes this operator. All three are self-adjoint by reversal and
uniform choice of port. We have
\[
           J^2=I,\qquad D^2=(d-2)D+rI,\qquad \|D\|=r.
\]
On vertex functions the adjacency operator is $A=dP_0JP_0$.
On mean-zero vertex functions its upper spectral bound is $2\sqrt r$.
Indeed we may impose Friedman's second eigenvalue theorem on the original
simple graphs, with error tending to zero~\cite{sparse-friedman,sparse-bordenave}.
Test the Rayleigh inequality first on centered bounded functions of fixed balls
and pass to the limit. These functions are dense by conditional expectation,
and the operators are bounded.

Take $1/4<b<1/2$, and write
\[
   \Delta=(1-2b)^2,\quad
   g=\frac{2\Delta}{\sqrt{9b^2+4\Delta}+3b},\quad
   \ell=1-b-g,\qquad \alpha=g(1-b),\qquad B_0=J-bD.
\]
For every mean-zero function $Z$,
\begin{equation}\label{gap}
              \alpha\|Z\|^2\le \|B_0 Z\|^2+\ell\langle Z,B_0 Z\rangle .
\end{equation}
To see this expand
\[
 B_0^2+b(d-2)B_0=(1+rb^2)I-bd(P_0J+JP_0-J).
\]
The operator $d(P_0J+JP_0-J)$ commutes with $J$ and acts on the range
of $P_0$ as $A$. Its spectral projection above $2\sqrt r$ on the centered space
therefore kills that range and its image under $J$. Their closed linear span
reduces $B_0$, whose spectrum there avoids $(-3b-g,g)$ by the quadratic
identity. On the orthogonal complement $B_0=J+bI$. Since $3b\ge1-b$
and $g\le1+b$, the whole centered spectrum avoids $(b-1,g)$.
This proves \eqref{gap} by applying $(B_0+(1-b)I)(B_0-gI)\succeq0$.

\subsection{Dependence between successive radii}\label{costlayers}
Entropy inequalities for typical processes on regular trees were studied by
Backhausz and Szegedy~\cite{sparse-bs}. We use the decreasing sequence of
neighborhood entropy differences of Backhausz, Bordenave and Szegedy~\cite{sparse-bbs},
related to the neighborhood counts of Bordenave and Caputo~\cite{sparse-bc}.
Here is the precise calculation with port numbers.
Let $V_n$ be the ball of radius $n$ about the vertex, with its ordered star
records and port numbers. In this appendix $n$ indexes radius.
Let $F_n$ be the two halves of the distinguished edge through distance $n-1$
on each side, ordered from the root, with the distinguished port numbers.
Set $V_0=T$, $F_0=S$, retaining just the state at radius zero on the edge.
Let $\mathcal V_n$ denote information $(V_n,i)$ and $\mathcal F_n$ that in $F_n$.
Then $\mathcal F_n\subseteq\mathcal V_n\subseteq\mathcal F_{n+1}$.

The edge record $F_{n+1}$ adds two increments to $F_n$, one on either side.
Let $I_n$ be their conditional mutual information given $F_n$.
Write $U_j$ for the opposite increment at slot $j$ of the root.
The increments $U_1,\ldots,U_d$ together with $V_n$ give $V_{n+1}$.
Let
\[
  T_n=\sum_{j=1}^d \HH(U_j\mid V_n)-\HH(U_1,\ldots,U_d\mid V_n),
       \qquad L_n=\tfrac d2 I_n+T_n .
\]
Thus $T_n$ is conditional total correlation.
If $h^*=\HH(U_i\mid F_n)$, the edge entropy increase is $2h^*-I_n$,
by reversal. The vertex increase is $d(h^*-I_n)-T_n$,
since the near increment together with $F_n$ is equivalent to $(V_n,i)$.
This includes the first increment, in which the incident port number is recorded.
The exponents $\HH(V_n)-(d/2)\HH(F_n)$ are nonnegative by
Section~\ref{tests}. Subtracting successive exponents gives
\begin{equation}\label{totalcost}
                            \sum_{n\ge0} L_n\le E.
\end{equation}

\subsection{Transporting a conditional mean}\label{transport}
Say a function $h_n$ of $\mathcal V_n$ has scale $K>0$ if one can attach a
variable with law $N(0,K^2)$ given $\mathcal F_n$ and conditional mean $h_n$
given $\mathcal V_n$. Then $h_n$ is centered given $\mathcal F_n$,
and $G_n=\|h_n\|^2\le u=K^2$. No simultaneous coupling at different vertices
is required. Put
\[
 C=DJ/2,\quad m_n=\E[J h_n\mid\mathcal V_n],\quad
 c_n=\langle Jh_n,DJh_n\rangle,\qquad B=4r/d=16/5 .
\]
\begin{lemma}\label{propag}
Given such an $h_n$, there is an $h_{n+1}$ of the same scale such that
$e_n=Ch_n-h_{n+1}$ satisfies
\begin{equation}\label{transportbound}
 \frac{\|e_n\|^2}{u}+
 \left(\sqrt{1-G_{n+1}/u}-\sqrt{1-G_n/u}\right)^2\le B L_n .
\end{equation}
The error is measurable on $\mathcal V_{n+1}$ and is orthogonal to
$\mathcal V_{n-1}$ for $n\ge1$.
\end{lemma}
\begin{proof}
Conditionally on $V_{n+1}$ use independent auxiliary variables $X_j$ from
the scale kernels at the opposite vertices looking back along each edge,
divided by $K$. Their means are $Y_j=(Jh_n)_j/K$, and the law of $X_i$
given $F_n$ at the uniform slot is standard normal $\gamma$.
For a fixed $V_n$ let $D_j$ be the divergence of the conditional law of $U_j$
from the law of $U_i$ at a uniform port with that same old edge record.
Let $T'$ be the total correlation of the increments at this $V_n$.
Then $\E\sum_j D_j=d I_n$ and $\E T'=T_n$.
Write $Q$ for the law of $X$ given $V_n$ and $Q_j$ for its marginals.
Data processing for relative entropy gives
\[
  \KL(Q_j\Vert\gamma)\le D_j,\qquad
  \KL(Q\Vert\textstyle\prod_j Q_j)\le T',\qquad
  \E\KL(Q\Vert\gamma^d)\le2L_n.
\]
The first statement uses the same kernel on the reference law, since the
opposite increment and the old edge record determine the opposite rooted ball.

Condition now on $V_n,i,U_i$, equivalently $\mathcal F_{n+1}$. The expected
divergence of the other $r$ variables from $\gamma^r$ is at most $rI_n+T_n$.
Before applying the kernels the expected divergence to the product of the
reference increment laws is
\[
 r h^*-\HH((U_j)_{j\ne i}\mid V_n,i,U_i)
       =r h^*-\big[d(h^*-I_n)-T_n-(h^*-I_n)\big].
\]
Form $Y=\sum_{j\ne i}X_j/\sqrt r$. Its expected conditional divergence from
$\gamma$ obeys the same bound. Couple $Y$ conditionally to a standard normal
$Z'$ with expected squared difference at most $2(rI_n+T_n)\le B L_n$
by Talagrand's Gaussian transport inequality~\cite{sparse-talagrand}.
This uses a coupling given the smaller record, extended by its conditional
kernel given $Y$. Set $h_{n+1}=K\E[Z'\mid\mathcal V_{n+1}]$.

The respective projections of $Y,Z'$ onto $\mathcal V_{n+1}$ are $Ch_n/K$
and $h_{n+1}/K$. Their residual parts have squared norms $1-G_n/u$ and
$1-G_{n+1}/u$. For the first, the conditional variances add by independence
given $V_{n+1}$, and averaging over the other slots uses reversal and the
unit second moment at a uniform slot. For the second use the standard normal law.
Pythagoras and the reverse triangle inequality give \eqref{transportbound}.
Finally $Jh_n$ is centered given $\mathcal F_n$ by reversal, and this
information contains $\mathcal V_{n-1}$ for $n\ge1$. Averaging over the
other ports preserves that orthogonality.
\end{proof}

\subsection{The covariance term}\label{covariance}
Fix a radius, write $L'=L_n\le .001$ and $U=G_n/u$,
and keep the conditional laws and vectors $X,Y_j$ in Lemma~\ref{propag}.
Let $m=\E[X\mid V_n]$ as a vector in $\R^d$. Thus $m_n=K m_i$
at the uniform slot. With $D$ also denoting the $d$-by-$d$ matrix with
ones off the diagonal and zeros on it, put $q(z)=z^{\mathsf T}Dz$.
Conditional independence at the larger ball gives
$\E q(X)=\E q((Y_j)_j)=dc_n/u$, with the first equality also valid
conditionally on $V_n$.

\begin{lemma}\label{covbound}
For $0<v<1/4$,
\begin{equation}\label{covineq}
 L'\ \ge\ -vd\,c_n/u
       +\frac{1-4v}{4}\E\|m\|^2
       -dr v^2 \min(1,U+24L'+7v).
\end{equation}
\end{lemma}
\begin{proof}
We first prove the option 1 in the minimum.
Write $M=I+2vD$, and use as reference $R=N(0,M^{-1})$
with common marginal variance
\[
  s=1+\frac{4rv^2}{(1+2rv)(1-2v)}\in[1,1+4rv^2].
\]
The covariance is bounded above by $2sI$, since $(1-2v)^{-1}\le2$.
The Gaussian H\"older inequality of Chen, Dafnis and Paouris~\cite[Theorem~1]{sparse-cdp}
bounds integrals of products of one-coordinate functions by the product of their
marginal $L^2$ norms. Testing the variational formula for relative entropy
against half the sum of the marginal log likelihoods gives
$\KL(Q\Vert R)\ge\frac12\sum_j\KL(Q_j\Vert R_j)$, by truncation if necessary.
Apply the inequality first to the centered translate of $Q$. Putting back the mean gives
\[
 \KL(Q\Vert R)-\tfrac12\sum_j\KL(Q_j\Vert R_j)
   \ge\tfrac12 m^{\mathsf T}(M-I/(2s))m
   \ge\tfrac{1-4v}{4}\|m\|^2 .
\]
Comparing densities and using the relative entropy bounds in Lemma~\ref{propag},
we get, pointwise given $V_n$,
\begin{align}
 T'+\tfrac12\sum D_j
 &\ge\KL(Q\Vert\gamma^d)-\tfrac12\sum_j\KL(Q_j\Vert\gamma)\notag\\
 &\ge -v\E[q(X)\mid V_n]+\tfrac{1-4v}{4}\|m\|^2+\tfrac12\log\det M
             +\tfrac d4\log s-\tfrac{1-1/s}4\E[\|X\|^2\mid V_n].
                  \label{gaussianKL}
\end{align}
The last two terms together have nonnegative expectation since
$\E\|X\|^2=d$. Also $-\tfrac12\log\det M\le dr v^2$, by integrating the
derivative $2drv/((1+2rv)(1-2v))\le2drv$. This proves the first option.

For the other option call a ball good if $\sum D_j\le1/2$.
Then $\|m\|^2\le2\sum D_j\le1$ by the Gaussian mean bound, obtained by
testing entropy against linear functions. The bad probability $p$ is at most
$4L'$. Write $F_n^j$ for the old edge record at $j$, and put
\[
 u_j=\E[Y_i^2\mid F_n=F_n^j],\qquad s_j=\E[Y_j^2\mid V_n],\qquad
 \beta_j=s_j-m_j^2.
\]
At a uniform slot, $Y_i$ is a conditional mean of a standard normal given the
old edge record and the opposite increment. Thus $u_j\le1$.
Moreover $\E\sum_j u_j=dU$ and $\E\sum_j u_j(s_j-u_j)=0$
by conditioning first at a uniform port.

On a good ball $(s_j-u_j)^2\le21D_j$. Indeed, for $Z=Y_i^2$ in the reference
law given the old record, the moments of $Z$ of order $k$ are bounded
by $(2k-1)!!$ by convexity. For either sign, the log moment generating function
of $\pm(Z-u_j)$ at $0\le\lambda<1/3$ is at most
$1.5\lambda^2/(1-3\lambda)$. Use $\log x\le x-1$ on the uncentered
moment generating function and bound the series after subtracting the linear
term, since successive ratios of $(2k-1)!!/k!$ are below two.
Take $\lambda=\sqrt{D_j}/(\sqrt{1.5}+3\sqrt{D_j})$ or a limit at zero in
the entropy inequality. This gives
$|s_j-u_j|\le\sqrt{6D_j}+3D_j$, proving the claim since $D_j\le1/2$.
Expanding $s_j^2=2u_js_j-u_j^2+(s_j-u_j)^2$ and using
$2u_js_j-u_j^2\ge-1$ even on bad balls yields
\begin{equation}\label{secondmean}
         \E\left[\one_{\rm good}\sum_j\beta_j^2\right]\le dU+dp+42L'.
\end{equation}

We also need
\begin{equation}\label{sixth}
                \E[\one_{\rm good}\|(Y_j)_j-m\|^6]\le800 .
\end{equation}
Jensen permits replacing $(Y_j)_j$ by $X$. The unconditional law of
$W=X-m$ has divergence at most $2L'$ from $\gamma^d$ by convexity,
since centering subtracts half the squared mean from the Gaussian divergence.
For $F(w)=\min(\|w\|^6,10^6)$ use the entropy inequality with
$\lambda=6/10^6$. The reference first and second moments of $F$ are at
most $315$ and $675675$ by the moments of $\chi^2_5$. By its power series
$e^x\le1+x+404(x/6)^2$ for $0\le x\le6$. Hence
\[
             \E F(W)\le315+(2L'+404\cdot675675/10^{12})/\lambda<695 .
\]
On a good ball $\|W\|>10$ requires $\|X\|>9$.
The function $s\mapsto((\sqrt{s}+1)^6-10^6)_+$ is convex by differentiation
above $81$ and the nonnegative jump of its derivative there.
Apply Jensen to the average of $d X_j^2$. The remaining tail expectation
is at most
\[
 (10/9)^6\,125\,\E[Z^6\one_{\{|Z|>4\}}]
 \le (10/9)^6\,250\,\phi(4)(4^5+5\cdot4^3+15\cdot4+15/4)<91
\]
for $Z\sim N(0,1)$, where $\phi$ is its density.
Here $9/\sqrt5>4$ and the uniform-slot marginal is normal.
The inequality follows by integration by parts and the normal tail bound.
This proves \eqref{sixth}.

On a good ball set $z=(Y_j)_j-m$ and test the divergence to the product
of its conditional marginals against the logarithm of the positive polynomial
\[
                        1-v q(z)+v^2 q(z)^2/2 .
\]
For $x\le0$ we have $1+x+x^2/2\ge e^x$, and for $x\ge0$ the log of this
polynomial in $x$ is at least $x-x^3/6$ by differentiation.
Since $-q(z)\le\|z\|^2$, the expected log under the joint law is at least
$-v\E[q(z)\mid V_n]-v^3\E[\|z\|^6\mid V_n]/6$.
Under the product law $q(z)$ has mean zero and second moment
$4\sum_{j<k}\beta_j\beta_k\le 2r\sum_j\beta_j^2$.
By data processing the divergence is at most $T'$. Using
$\log(1+x)\le x$ and $q(m)\ge-\|m\|^2$ gives
\[
 T'+\tfrac12\sum_jD_j\ge
 -v\E[q(X)\mid V_n]+\tfrac{1-4v}{4}\|m\|^2
       -r v^2\sum_j\beta_j^2-\tfrac16v^3\E[\|z\|^6\mid V_n].
\]
On bad balls use \eqref{gaussianKL} instead, replacing the last two subtractions
by $dr v^2+r v^2\E[\|X\|^2\mid V_n]$ as allowed by the bounds on $s$.
Testing $\KL(Q\Vert\gamma^d)$ against $\|X\|^2/4$ and integrating over bad
balls gives $\E[\one_{\rm bad}\|X\|^2]\le8L'+2pd\log2$.
Together with \eqref{secondmean} and \eqref{sixth} the total subtraction
divided by $dr v^2$ is at most
\[
           U+2p+50L'/d+2p\log2+800v/(6dr)\le U+24L'+7v .
\]
This proves the second option.
\end{proof}

\subsection{A finite spectral inequality}\label{radial}
Take any centered function $f=f(S)$ and any starting function $h_0$ of scale
$K$. With the notation of \eqref{gap} put
\[
 F=\|f\|^2,\quad A_0=\langle f,B_0 f\rangle,\qquad
 w=B_0 f-h_0,\qquad \omega=\|w\|.
\]
A useful $f$ makes the state-dependent part of $B_0f$ nearly constant.
The choice of $h_0$ will approximate the remaining fluctuation.
Fix a ratio $\nu\in[2b,1)$, and define
\[
 \begin{aligned}
 k&=2b,\quad t=\nu^2,\quad \rho=k/\nu,\quad \delta=1-\rho,\quad
 \alpha'=\alpha-\delta(1-k\nu),\qquad b'=b+\tfrac34\delta k\nu/\ell,\\
 Q&=bD-\ell I,\qquad q=\|Q\|=\max(1-g,5b-1+g).
 \end{aligned}
\]
Use only parameters with $\ell>0$ and $\alpha'\ge0$.
Here $k$ denotes the local parameter $2b$ throughout this subsection.
Use the functions of Lemma~\ref{propag} to form
\begin{align*}
 Z&=f-\sum_{n\ge0}\nu^n J h_n,\qquad e=B_0 Z,\\
 W_0&=w,\qquad W_{n+1}=\rho Ch_n-h_{n+1}=\rho e_n-\delta h_{n+1},
              \qquad Y_n=h_n-2QW_n/\ell .
\end{align*}
The series converge in mean square by the uniform norm bounds.
The $h_n$ are mutually orthogonal since $\mathcal V_{n-1}\subseteq\mathcal F_n$.
The same is true of $Jh_n$, which are also orthogonal to $f$.
Thus $\|Z\|^2=F+\sum t^nG_n$, and direct substitution gives $e=\sum\nu^nW_n$.

Write $a_n=\langle h_n,Jh_n\rangle=\langle h_n,m_n\rangle$.
Two useful expansions are
\begin{align}
 \|e\|^2&=\sum t^n\|W_n\|^2+2b\sum t^n\langle DW_n,m_n\rangle,\notag\\
 \langle Z,e\rangle&=A_0-\sum t^n(a_n+bc_n)
                             -2\sum t^n\langle W_n,m_n\rangle .\label{cross}
\end{align}
In fact $W_n$ is measurable on $\mathcal V_n$ and orthogonal to
$\mathcal V_{n-2}$ for $n\ge2$. The projection of $W_{n+1}$ onto $\mathcal V_n$
is $b Dm_n/\nu$, proving the first identity. In the quadratic form on $Z$,
the terms against $f$ beyond its own term contribute
$-2(a_0+\langle W_0,m_0\rangle)$. Only the index zero contributes since
$B_0f$ is measurable on $\mathcal V_0$.
The diagonal terms on the series are $t^n(a_n-bc_n)$.
Mixed terms of $J$ at different indices vanish by the nested edge records.
For $D$, the adjacent terms are
$-2t^{n+1}(a_{n+1}+\langle W_{n+1},m_{n+1}\rangle)$ since
$bDJh_n=\nu(h_{n+1}+W_{n+1})$. At greater distances the terms vanish by
conditioning, giving \eqref{cross}.

Using $\|C h_n\|^2=G_n+3c_n/4$ we have
\[
 \|W_{n+1}\|^2=\rho\|e_n\|^2-\rho\delta(G_n+\tfrac34c_n)+\delta G_{n+1}.
\]
Insert this and \eqref{cross} into \eqref{gap}, shifting the last sum by one index.
The result is
\begin{equation}\label{beforebound}
\begin{aligned}
 \alpha F+\delta G_0+\alpha'\sum t^nG_n
 &\le \omega^2+k\nu\sum t^n\|e_n\|^2\\
 &\quad+\ell\left[A_0+\sum t^n(-\langle Y_n,m_n\rangle-b'c_n)\right].
\end{aligned}
\end{equation}

Take bounds $G_-\le G_0\le G_+$, $U=\min(1,G_+/u)$, and let
$0<\mathcal B\le .001$ be any upper budget on $\sum L_n$.
For $0<z<1$ put
\[
 P_z=\sqrt{\mathcal B/(1-z^2)},\qquad
 D_* = 2\sqrt B\sqrt{(1-G_-/u)_+}.
\]
The following finite quantities give bounds for the whole series.
\begin{align}
 N&=\max\left(G_-,\frac{G_--tu(D_*P_t+B\mathcal B/(1-t))}{1-t}\right)
              \le \sum_{n\ge0} t^n G_n,\notag\\
 V_z&=\frac{\min(1,U+D_*zP_z)}{1-z}\ \ge\sum_{n\ge0}z^n G_n/u,\notag\\
 V_z^*&=\frac{z\min(1,U+D_*P_z+B\mathcal B)}{1-z}\
                         \ge\sum_{n\ge1} z^n G_n/u .\label{normseries}
\end{align}
Indeed let $v_n=\sqrt{1-G_n/u}$. By \eqref{transportbound},
$\sum (v_{n+1}-v_n)^2\le B\mathcal B$.
Telescoping and Cauchy--Schwarz give
$|\sum z^n(v_n-v_0)|\le \sqrt B\,zP_z/(1-z)$.
Also $(v_n-v_0)^2\le nB\mathcal B$.
Expand $1-v_n^2$ around $v_0$ and use the trivial bounds between zero and one.
For the last sum subtract the actual initial term before inserting $U$.
The additional $B\mathcal B$ in $V_z^*$ is harmless.

Now use $z=t^2$, $A_*=2q/\ell$, $C_*=1+A_*\delta$.
For $n\ge1$, $\|Y_n\|\le C_*\sqrt{G_n}+A_*\rho\|e_{n-1}\|$.
Squaring, using $\sqrt{G_n}\le K$ in the cross term, and summing gives
\[
 \sum z^n\|Y_n\|^2/u\le H_*=
 \frac{\|Y_0\|^2}{u}+C_*^2 V_z^*+
 2A_* C_*\rho\sqrt B\,zP_z+A_*^2\rho^2 B z\mathcal B .
\]
Choose $\theta>0$ with $4b'\theta<1$ and put $\eta_n=\theta t^n$.
Apply Lemma~\ref{covbound} with $v=b'\eta_n$. Since
$\|m_n\|^2=u\E\|m\|^2/d$, completing the square yields
\begin{align*}
 -\langle Y_n,m_n\rangle-b'c_n
 &\le u\left[\frac{L_n}{d\eta_n}
   +r(b')^2\eta_n\min(1,G_n/u+24L_n+7b'\eta_n)\right]
              +\frac{\eta_n\|Y_n\|^2}{1-4b'\eta_n}.
\end{align*}
It follows from \eqref{beforebound} and \eqref{transportbound} that necessarily
\begin{equation}\label{spectest}
\boxed{\displaystyle
 \alpha F+\delta G_-+\alpha' N
 \ \le\ \omega^2+k\nu B u\mathcal B+
 \ell\left[A_0+u\left(
  \frac{\mathcal B}{d\theta}+
    \theta\left(r(b')^2 V+\frac{H_*}{1-4b'\theta}\right)
                      \right)\right] }
\end{equation}
where $V=\min(1/(1-z),V_z+24\mathcal B+7b'\theta/(1-t^3))$.
The test uses $\nu=2b+(1-2b)\cdot .1$ and
$\theta=1.02\sqrt{\mathcal B(1-z)/(d(1+4(b')^2))}$, interpreting decimal trial
parameters as the nearest binary64 numbers. All domain and sign conditions
are checked. Only upper bounds are needed on $\omega^2,\|Y_0\|$ and $A_0$,
and a lower bound on $F$. An upper bound on the required scale serves as $K$
itself, since one can always add independent Gaussian noise to the attached variable.

\section{Verifying the remaining region}\label{sectorapp}
We now apply \eqref{spectest} in \eqref{narrow}. The numerical task is to bound
the choice of an initial vector and its scale \emph{uniformly} on a box of
frequencies. A reference table bounds the departure of any possible table
from that reference. This lets us verify the inequalities without subdividing
a simplex of star probabilities.

\subsection{Coordinates and the third symbol}\label{ports}
Return to $s$ for guard density. For each fixed group let $e_i$ be its
unique-sender mass, and use $a=a_3$, $r_3$ for the third group.
Write
\[
 b_i=P_{i0}=P_{0i}=r_i+e_i/5,\quad P_{ii}=a_i-r_i-2e_i/5,\quad
 \lambda=P_{13}+P_{23},\qquad U=P_{12}+\lambda .
\]
There are no forest parameters in this appendix.
By \eqref{simplemass}, $3b_i/4\le r_i\le b_i$ and $b_i\le4a_i/5$.
Exchange symbols 1 and 2 as necessary to have
$\xi=((a_1+r_1)-(a_2+r_2))/2\ge0$. Since $\sum(a_i+r_i)=1-R$,
\begin{align*}
 P_{00}&=R-2U,\\
 P_{11}&=(1-R)/2+\xi-2b_1-(a+r_3)/2,\\
 P_{22}&=(1-R)/2-\xi-2b_2-(a+r_3)/2 .
\end{align*}
The second subdivision uses $(R,\xi,b_1,b_2,U)$ in
\[
     [.0899,.1601]\times[0,.15]\times[0,.289]^2\times[0,.081].
\]
Indeed $2\xi\le1.6(.36)-.277$ and $U\le R/2$.
In addition to nonnegativity and the above bounds, the filters use
\[
 \begin{aligned}
 R+\tfrac34(b_1+b_2)&\le.41,& R+b_1+b_2&\ge.333,\\
 5b_i+10U&\ge.3538,& \tfrac34 b_i&\le1.5b_j+.0019+4U,\quad \{i,j\}=\{1,2\}.
 \end{aligned}
\]
The first line uses $1-R=\sum(a_i+r_i)$. The total density of $X$ vertices
is at most $10U$, that of any $X_i$ at most $5U$ by reversal of the marks.
So $C\ge .18-5U$. At most $3a$ of the $C$ mass involves symbol 3
since $5r_3\le3a$. The others have two or three contacts with each of 1 and 2.
This gives $5b_i\ge2(.18-5U-3a)$. For the last inequality bound $5r_i$ by
$1.5\cdot 5r_j+9a+4\cdot5U$, since conflicts involving 3 have at most
three contacts of type $i$. The implementation rounds these ranges outwards.

\subsection{A budget for the test}\label{sectorloss}
Call a star ordinary if no port mentions symbol 3. There are 21 possibilities,
using nine states $00,01,02,10,20,11,22,12,21$. Indeed there are two $Z$,
three $C$, six $X$ and ten fixed words up to port order.
Let $\bar j$ reverse a state, $n_{tj}$ count its appearances in word $t$,
and $\gamma_t$ be the contribution in Lemma~\ref{rec}.
For positive state prices $z_j$ and $0<\eta\le1$ put
\[
 W_t=M_t\eta^{2\gamma_t}\prod_j z_j^{n_{tj}},\qquad
 Z=\sum_{t\ {\rm ordinary}} W_t,\qquad q_t=W_t/Z .
\]
The $q_t$ form our reference distribution, with no consistency conditions imposed.
Choose $0<k_0\le8$ and put price $k_0 a$ on exterior $03$ contacts.

Include the $A_3$ words and the pairing terms for $33,30,03$, subtracting
the log price $5r_3\log(k_0 a)$ for exterior $03$ contacts.
This part is at most $J(a;k_0a)+5r_3/2$ by Appendix~\ref{fixed} with zero forest
parameters. It is zero at $a=0$. Given $0<a\le A\le .00101$, put
$l_0=1-5k_0^2 A/4$, $D(l)=1+l+l^2+l^3+l^4$. Then
\[
 J(a;k_0a)/a\le j(A)=
       \log\frac{256}{k_0^3D(l_0)^3}-(l_0+l_0^2+l_0^3)/2 .
\]
Indeed at the optimum in \eqref{plainfixed},
$k_0^2a=(1-l)(D(l)-l^4)/D(l)$ gives $l\ge l_0$,
the exact factor inside the logarithm is
$(D(l)-l^4)^4/(k_0^3 D(l)^3)$, and $D(l)\le5$.

For $U>0$ set $\nu=\lambda/U$.
Scale both $z_{12}$ and $z_{21}$ by $\sqrt{1-\nu}$, and for $i=1,2$
use $z_{i3}z_{3i}=z_{12}z_{21}P_{i3}/U$, with the original prices on the right.
The mark pairing contribution minus the log prices is now
$5U\log(U/(z_{12}z_{21}))$. At zero masses take limits, using $\nu=0$
when $U=0$. The total weight of $Z$ words with two marks is unchanged.
For the $X$ words define
\begin{align*}
 L(t)&=t^2(5t^2+20t z_{00}+30z_{00}^2),\\
 X_*&=\eta(z_{12} L(z_{01})+z_{21} L(z_{02}))/Z,\\
 V(A)&=\frac{2 k_0\eta}{Z}
  \sqrt{z_{12}z_{21}(L(z_{01})+L(z_{02}))
      (5(k_0 A)^2+20k_0 A z_{00}+30z_{00}^2)} .
\end{align*}
For each pair involving 3, choose the ratio of the two prices to equalize the
two endpoint weights while keeping their product fixed. Each pair then contributes
twice the geometric mean. Cauchy--Schwarz over the two pairs gives a total
at most $a V(A)\sqrt\nu$ after division by $Z$. The ordinary endpoint terms
contribute $X_*\sqrt{1-\nu}$. Let $C(A)$ be the sum of weights of $C$
words involving 3 at price $k_0A$, divided by $AZ$. This is the part containing
the third variable in the polynomial $C_*$ of Appendix~\ref{exterior}, with
$u=z_{00}$, $(z_1,z_2,z_3)=(z_{01},z_{02},k_0A)$, all $b_{ij}=1$ and the
factor $\eta^2/(AZ)$. At $a\le A$ the normalized sum is at most $a C(A)$
since every term contains at least one such contact.

For a box take the expression
\[
             \log Z - 2H\log\eta +
              \tfrac52\sum_{j}\widetilde P_j
                       \log\frac{\widetilde P_j}{z_j z_{\bar j}},
\]
where $\widetilde P$ uses $U$ in place of each of $P_{12},P_{21}$ and the
actual $P_{11},P_{22}$. Take secants of the nine convex terms on intervals
containing the feasible frequencies, including possible zeros.
For the two diagonal frequencies allow the subtracted $(a+r_3)/2$
to range from zero to $.8\cdot .00101$. Set that quantity to zero
\emph{after} taking secants and maximize the resulting affine function over
the box, obtaining $\widehat B$. If $\alpha$ is the mean of the two diagonal
secant slopes before the factor $5/2$, the bound at the actual frequencies
must include $-\tfrac52\alpha(a+r_3)$.

For each remaining star of raw weight $W'$ use
$p\log(W'/(Zp))\le W'/Z-p$. The remaining stars have mass $1-a$ and
guard contribution at most $H$. Thus normalization and the linear mass terms
give $a(1-\log Z)$ beyond the baseline. Combining this with the bound on $J$
and $r_3\le3a/5$ gives
\begin{equation}\label{firstsector}
 \begin{aligned}
 D_A&=j(A)+1-\log Z-\tfrac52\alpha+\tfrac32(1-\alpha)_+ + C(A),\\
 E &\le \widehat B+aD_A+X_*(\sqrt{1-\nu}-1)+aV(A)\sqrt\nu\\
   &\le \widehat B+a\left(D_A+A V(A)^2/(2X_*)\right).
 \end{aligned}
\end{equation}
The last step uses $\sqrt{X_*^2+a^2 V^2}\le X_*+a^2 V^2/(2X_*)$.
This can exclude a whole box. If the coefficient of $a$ is negative then
$E\ge0$ also gives an upper bound on $a$, so one can decrease $A$ and repeat.

For the next step require $U\ge U_*>0$ throughout the box.
Exclude $\nu\ge1/8$ by checking $\widehat B+A(D_A)_++A V(A)-X_*/16<0$
in the first line for $E$ in \eqref{firstsector}. Now retain the full
ordinary divergence term at the original $q_t$,
\[
           D=\sum_{t\ {\rm ordinary}}\left(p_t\log(p_t/q_t)-p_t+q_t\right)\ge0 .
\]
The correction for scaling the ordinary marks is
$5(U-\lambda)\log(1-\nu)\le-4.375\lambda$.
The new $Z$ words contribute at most $z_*\lambda/U_*$, with
$z_*=20 z_{00}^3 z_{12}z_{21}/Z$.
Write $x$ for the total mass of $X_i$ receiving 3, equal to the mass of
$X_3$ receiving $i$ summed over $i=1,2$. Multiply the weights of the former
alone by 2 before equalizing the two endpoint weights. This allows subtraction
of $x\log2$ from the bound. The new endpoint weight is at most
\[
             \sqrt2 a V(A)\sqrt{\lambda/U_*}
                \le .7\lambda+2a A V(A)^2/(2.8 U_*).
\]
Consequently
\begin{equation}\label{jointbudget}
 \begin{gathered}
 E+D+c_a a+c_\lambda\lambda+c_x x\le\widehat B,\\
 c_a=-D_A-\frac{2 A V(A)^2}{2.8 U_*},\qquad
 c_\lambda=4.375-z_*/U_*-.7,\qquad c_x=\log2 .
 \end{gathered}
\end{equation}
We use this test only with positive lower bounds on all three coefficients.
The use of unordered stars above is conservative because of \eqref{unordered}.

\subsection{Controlling all ordinary words at once}\label{ordinary}
Suppose $\widehat B\in(0,.001]$. On the ordinary words write
$\delta_t=p_t-q_t$. Integrating the second derivative of the divergence
twice and applying convexity of $1/x$ yields
\[
  p\log(p/q)-p+q
   = \delta^2\int_0^1\frac{1-u}{q+u\delta}\,du
   \ \ge\ \frac{\delta^2}{2(q+\delta/3)} .
\]
Use continuous limits at $p=0$. Solving the resulting quadratic for the largest
possible positive displacement of each coordinate gives
\begin{equation}\label{ellipsoid}
 \sum_t\frac{\delta_t^2}{w_t}\le2D,\qquad
 w_t=q_t+\tfrac13\left(\widehat B/3+
                   \sqrt{2q_t\widehat B+(\widehat B/3)^2}\right).
\end{equation}
Use $T_*$ as an upper bound on $D+c_a a+c_\lambda\lambda+c_x x$.

For an upper bound on the expectation of a statistic of all stars,
first average the statistic over the uniform incident port, giving $u_t$.
Subtract any linear combination of the constant and the reversal differences
$n_{01}-n_{10},n_{02}-n_{20},n_{12}-n_{21}$ (suppressing $t$ in these
subscripts), adding back only the constant coefficient. One can also subtract
a nonnegative multiple of $\gamma_t$ and add back that multiple of $H$.
For the resulting residuals $u'_t$, the ordinary contribution is at most
\[
       \sum q_t u'_t+\sqrt{2D S},\qquad S=\sum w_t (u'_t)^2
\]
by \eqref{ellipsoid}. Use the following bounds on the rest, including zero
in every maximum.
\begin{itemize}
\item For $A_3$ take $a$ times the maximum residual. For conflicts involving 3
take $3a$ times the maximum residual per contact of type 3.
\item Pair $X_i$ receiving 3 with $X_3$ receiving $i$ and use $x$ times the
maximum sum of the two residuals. For $Z$ involving 3 take $5\lambda$ times
the maximum residual, since their total mass is $5\lambda-x$.
\end{itemize}
Thus these terms are at most $R_*(T_*-D)$, where $R_*$ is the maximum of
the three coefficient ratios to $c_a,c_\lambda,c_x$.
The maximum of $\sqrt{2DS}+R_*(T_*-D)$ for $0\le D\le T_*$
is $\sqrt{2T_*S}$ when $S\ge2R_*^2T_*$, and $R_*T_*+S/(2R_*)$ otherwise.
The latter is an upper bound in either case if $R_*>0$.
Least squares proposes the linear combination, with the angular estimate also
trying subtraction of $2.625\,\gamma_t$.

\subsection{A conditional Gaussian scale}\label{prefix}
We explain how to choose $h_0$ and certify the scale in Lemma~\ref{propag}.
On ordinary stars let $R_{tj}=n_{tj}/5$. An array $g_{tj}$ on these
occurrences is \emph{reference-centered} if
$\sum_t q_t R_{tj}g_{tj}=0$ at every state $j$.
Write $\bar g$ for the array centered within each state at the
actual ordinary masses $p_t R_{tj}$. Extend both arrays by zero on the
other stars. To certify a scale for $\bar g$ it suffices to do so on ordinary
stars conditional on each state. On the other stars we can use an independent
Gaussian, which gives conditional mean zero.

For a centered finite distribution, order its values decreasingly.
At every prefix of probability $x$ require the unnormalized first moment to
be at most $K\psi(x)$ where $\psi(x)=\phi(\Phi^{-1}(x))$ and $\Phi$ is
the standard normal distribution function, with $\psi(0)=\psi(1)=0$.
This suffices for scale $K$. Indeed, consider the set of possible vectors of
first moments over bins of a centered normal of variance $K^2$, at prescribed
bin probabilities and allowing fractional allocations. It is convex and compact
by weak compactness of the allocations in $L^2$. Its support function at any
coefficient vector is obtained by assigning the highest quantiles to the largest
coefficients. The top partial moment of the Gaussian of mass $x$ is $K\psi(x)$.
The tests imply the inequality at all masses by linear interpolation and
concavity of $\psi$. Thus summation by parts after sorting the coefficients gives
all the support inequalities for the proposed vector of bin moments.
Separation yields the required allocation, giving a kernel with the specified
conditional means.

Fix a state, suppress $j$, let $R_t=R_{tj}$ and write
\[
 v=\sum p_tR_t,\qquad v_0=\sum q_tR_t,\qquad
 v_{\min}=v_0-\sqrt{2\widehat B\sum w_t R_t^2}.
\]
Test only when $v_{\min}>0$, so $v_{\min}\le v\le2v_0-v_{\min}$.
For a prefix indicator $\pi_t$ in decreasing order of $g_t$ put
$x=\sum p_tR_t\pi_t/v$, $x_0=\sum q_tR_t\pi_t/v_0$. Then
\[
     |x-x_0|\le\sqrt{2T_*\sum w_tR_t^2(\pi_t-x_0)^2}/v_{\min}
\]
by \eqref{ellipsoid}. Intersect this interval with $[0,1]$.
Take a chord $c+lx$ below $\psi$ on it, using certified lower values
at its two endpoints. To obtain these values take a polygon with knots
at normal deviates $0,1/64,\ldots,3$ on the lower half, reflect across $1/2$
and include both endpoints. On the lower half round knot probabilities upwards
and densities downwards to keep the polygon below the concave diagram.
The code encloses $\pi$ by Machin's formula and alternating series,
then uses the Taylor polynomial through odd degree 49 for $\exp(-y)$
and its integral with $y=z^2/2$. The omitted remainders are nonnegative.

We require $\sum p_tR_tg_t(\pi_t-x)\le K\sum p_tR_t(c+l\pi_t)$.
Put
\[
 B_0=\sum q_t R_t(c+l\pi_t),\quad K_0=\sum q_t R_t g_t\pi_t/B_0,
 \qquad B_-=B_0-\sqrt{2T_*\sum w_tR_t^2(c+l\pi_t)^2}.
\]
Require $B_->0$. At $K_0$ the difference is
$\sum\delta_tR_t[g_t(\pi_t-x)-K_0(c+l\pi_t)]$ by reference centering.
Its upper bound is
\[
        L_*=\sqrt{2T_*\max_{x}\sum w_tR_t^2
                      [g_t(\pi_t-x)-K_0(c+l\pi_t)]^2},
\]
using just the two interval endpoints by convexity.
Order by the lower bounds of the $g_t$ enclosures and let $\epsilon$ bound
their widths. Take the maximum of $K_0+(L_*+4\epsilon)/B_-$ over
proper nonempty prefixes and all states. This absorbs ordering ambiguity.
In fact the difference between the optimal conditional partial moment and the
interpolant in the chosen order is at most $\epsilon\min(x,1-x)$, by matching
equal masses of omitted and added terms. Each inversion is worth at most
$\epsilon$ per unit mass. The buffer $4\epsilon$ at each interior knot before
division by $v\le1$ suffices between the knots by concavity. On the first and
last intervals it interpolates to zero at the respective endpoints and still
dominates the error. A state with only one supported value has no scale cost.

\subsection{The initial functions and residual}\label{innov}
Choose a trial function $f^0$ of the state, vanishing on $00$ and on states
mentioning 3. Use its centered version $f=f^0-\mu$, $\mu=\E f^0$.
With $D_{\rm op}$ now denoting the operator summing the other four values,
put $Y=(J-bD_{\rm op})f^0$. In star coordinates
\[
 Y_{tj}=f^0(\bar j)-b\left(\sum_i n_{ti} f^0(i)- f^0(j)\right).
\]
Use Appendix~\ref{ordinary} to bound both signs of $\mu$ and the expectations
needed for
\[
         F=\E[(f^0)^2]-\mu^2,\qquad A_0=\E[f^0Y]+(4b-1)\mu^2 .
\]
Here the identity for $A_0$ uses that the constant is an eigenfunction of
$J-bD_{\rm op}$ with eigenvalue $1-4b$.

For any reference-centered array $a$ on ordinary stars define
\[
 \mathcal Q(a)=\max_j \frac{\sum_t w_t R_{tj}a_{tj}^2}{v_{\min,j}}.
\]
For $D$ in \eqref{jointbudget} we have $\|\bar a-a\|^2\le2D\mathcal Q(a)$.
The loss at $j$ is
$(\sum_t \delta_t R_{tj}a_{tj})^2/v_j$.
Cauchy--Schwarz bounds this by $\mathcal Q(a)\sum_t\delta_t^2R_{tj}/w_t$.
Sum over states and use \eqref{ellipsoid}.
There is one factor $R_{tj}$ in $\mathcal Q$, whereas the prefix
probability estimate in Appendix~\ref{prefix} involves its square.

Let $y_j$ be the reference mean of $Y$ within state $j$ and put $a^0=Y-y_j$
on ordinary stars. Take any other reference-centered array $a^1$ there and
extend both by zero on the other stars. Define
\[
 z=a^0-a^1,\quad h_0=\bar a^1,\quad
 w_*=(J-bD_{\rm op})f-\bar a^0,\qquad w=w_*+\bar z.
\]
The two summands in $w$ are orthogonal since the first is constant within
each state on ordinary stars. To bound $\|w_*\|$, use any common constant
$c$, bounding the variance of $Y-\bar a^0$ by its second moment about $c$.
Put
\[
 O^2=\sum_j(2v_{0,j}-v_{\min,j})(y_j-c)^2,\qquad
 \Omega=O+\sqrt{2D\mathcal Q(a^0)+R'(T_*-D)} .
\]
Here $R'$ is a maximum ratio as in Appendix~\ref{ordinary} for $(Y-c)^2$
on the other stars. In the calculation one can charge the $X_3$ term $c^2$
together with the $Z$ terms, since together they have mass $5\lambda$.
On ordinary stars use the triangle inequality and the centering bound,
then combine the two parts in Euclidean norm to obtain $\|w_*\|\le\Omega$.

Check the Gaussian scale on $a^1$ as in Appendix~\ref{prefix}.
By orthogonal projection,
\begin{align*}
 \E[(a^1)^2]-2D\mathcal Q(a^1)&\le G_0\le \E[(a^1)^2],\\
                   \omega^2&\le \Omega^2+\E[z^2].
\end{align*}
For $Q=bD_{\rm op}-\ell I$ as in Appendix~\ref{radial}, define
$Z_*=\E[(a^1-2Qz/\ell)^2]$. From $Y_0=h_0-2Qw/\ell$ we have
\[
 \|Y_0\|\le \sqrt{Z_*}+\sqrt{2D\mathcal Q(a^1)}
              +\frac{2q}{\ell}\left(\Omega+\sqrt{2D\mathcal Q(z)}\right).
\]
All three expectations are linear statistics of stars.
For $Z_*$ the operator on $z$ sums the other slots of the same star.
We keep the normalization and reversal identities when bounding the
expectations even though these arrays vanish off the ordinary stars.

\paragraph{Choice of proposals and subdivisions.}
Power iteration on the matrix of conditional expected counts of the other
states after reversal at the reference table proposes $f^0$ and $b$.
For $a^1$, in decreasing order of $a^0$ within each state, take consecutive
increments of the Gaussian partial mean with trial scale $.58b/.443$
at the cumulative reference probabilities. Divide by the individual
probabilities and subtract the original values. Pool adjacent blocks of
corrections while a left block has larger mean than the next one, taking
probability-weighted means. Apply the corrections and recenter at the
reference masses. This can lower the required scale at the expense of
a new residual. No optimality claim about the proposals is used.

Partition the allowance outside the neighborhood budget in \eqref{jointbudget}
into intervals $[l,i]\widehat B/128$, using larger intervals when possible.
Take $\mathcal B=(1-l/128)\widehat B$ in \eqref{spectest} and
$T_*=i\widehat B/128$ for the remaining terms.
Recompute the Gaussian scale and linear bounds with this allowance.
Split $D/T_*$ into subintervals $[a,b]/32$ with integer endpoints.
On each one, use $D\le bT_*/32$ and bound the other costs
$c_a a_3+c_\lambda\lambda+c_x x$ by $(1-a/32)T_*$
in the residuals and angular estimate. Here $a,b$ are just subdivision indices.
If a whole interval passes already, its children need no further check.
The spectral test requires strict violation of \eqref{spectest} in every part.
A failed trial can only lead to further subdivision or failure of the verifier.
This proves the second assertion of Proposition~\ref{exclusion} with the
calculation in Section~\ref{replay}.

\section{Pricing neighboring stars}\label{responseapp}
This appendix proves the reduction used for the mixed degrees in
Proposition~\ref{uppercalc}. All expectations in this appendix are conditional
on the degree tree when the scores are integrated. The argument permits arbitrary
dependence between degrees. The only identity involving the law of the tree is
exchange of endpoints in a sum over directed edges.

\subsection{Comparison with attainable steps}\label{steps}
Use the signed probability coordinates of Section~\ref{partial}.
An array is attainable if it is obtained by partial steps from all negative.
The proof of \eqref{gradient} permits one to take different steps at each threshold.
The difficulty in mixtures of degrees is that even the response to a table
depending just on the two endpoint degrees and scores can depend on all neighbor
degrees. Iterating this calculation directly would bring in more distant degrees.

Fix an attainable array $a$ and any increasing sequence of proposals
$a=q_0\le q_1\le\cdots\le q_m$ depending only on the two degrees and scores.
Here $m=2$ or $3$. Take increasing lower responses
\[
       a\le u_0\le\cdots\le u_{m-1},\qquad u_j\le\mathcal T(q_j).
\]
Each $u_j$ can depend also on all degrees at the sender's star.
Writing $\wedge$ for coordinatewise minimum, define
\[
        c_0=a,\qquad c_j=q_j\wedge u_{j-1}\wedge\mathcal T(c_{j-1}).
\]
These are partial steps since $c_{j-1}\le c_j\le\mathcal T(c_{j-1})$
by induction and monotonicity. Thus $J(p_*)\le J(c_m)$.
Define the nonnegative displacements
\[
 L_j=(q_j-u_{j-1})_+,\quad U_j=(q_j-u_0)_+,\quad E_j=U_j-L_j,
                 \qquad d_j=q_j-c_j=L_j+\delta_j .
\]
Then $\delta_1=0$ and
\begin{equation}\label{clipping}
             0\le\delta_j\le E_j,\qquad
             \delta_j\le\mathcal T(q_{j-1})-\mathcal T(c_{j-1}).
\end{equation}
Indeed $\mathcal T(c_{j-1})\ge\mathcal T(a)\ge u_0$ and
$q_j\wedge u_{j-1}\le\mathcal T(q_{j-1})$.
The $L_j$ and $U_j$ only require one star.

At the last step write
\[
 K=R\big(\mathcal T(q_m)-q_m+L_m/2\big),\qquad
 H=K+RU_m/2,
\]
where $R$ exchanges coordinates.
Integrating \eqref{gradient} along $q_m-sd_m$ for $0\le s\le1$ and using
monotonicity of the response gives
\begin{align}
 J(c_m)-J(q_m)
 &\le\sum_e d_{m,e}\cdot R\big(\mathcal T(q_m)_{\bar e}-q_{m,\bar e}
                                      +d_{m,\bar e}/2\big)\notag\\
 &\le\sum_e\left[L_{m,e}\cdot K_{\bar e}+\delta_{m,e}\cdot H_{\bar e}\right].
                      \label{defect}
\end{align}
For the second inequality expand the quadratic term. The two cross terms
are equal after edge reversal, and in the remaining quadratic term use
$R\delta_{m,\bar e}\le R(U_{m,\bar e}-L_{m,\bar e})$.

\subsection{Moving a displacement back one step}\label{movecharge}
Choose multipliers $\lambda_{j,e}$ in $[0,1]^2$ for $2\le j\le m$,
depending only on endpoint degrees and scores.
We construct a nonnegative vector $G_{j,\bar e}$ depending on the star at the
head of $e$ and the two scores such that
\begin{equation}\label{oneback}
 \sum_e\lambda_{j,e}\cdot\delta_{j,e}
        \le \sum_e d_{j-1,e}\cdot G_{j,\bar e}.
\end{equation}
By \eqref{clipping} it suffices to differentiate the response on the segment from
$c_{j-1}$ to $q_{j-1}$. At a vertex $v$, consider an input from neighbor $i$
and an output to another neighbor $l$. Form $A,B,C$ as in \eqref{response}
on the slots other than $i,l$ at a point of the segment. The matrix of derivatives
in signed coordinates before integration is
\[
    \begin{pmatrix} C & B-C\\ A-C&C\end{pmatrix}
       \quad\text{at a free vertex},\qquad
    \begin{pmatrix}0&B\\0&0\end{pmatrix}
       \quad\text{at a pin}.
\]
It is nonnegative with column sums at most one.
Write $(\lambda_P,\lambda_M)=\lambda_{j,v\to l}$. At a free vertex the weighted
coefficients of the two input variations are
\[
         \lambda_M A+(\lambda_P-\lambda_M)C,\qquad
         \lambda_P B+(\lambda_M-\lambda_P)C .
\]
Upper-bound these by taking positive parts of the differences and bounding the
three products by products with individual factors
\begin{equation}\label{envelope}
      1-P(a),\qquad 1-M(q_{j-1}),\qquad 1-P(a)-M(q_{j-1}),
\end{equation}
respectively. This is valid throughout the segment by stochastic order.
At a pin use just $\lambda_P B$ in the second coordinate and zero in the first.
Alternatively, for a free vertex, bound both weighted columns by the respective
first two products times $\max(\lambda_P,\lambda_M)$.
We use this latter estimate with two steps and the separate multipliers with three.

Sum these upper bounds over $l\ne i$ and condition on the scores at $v,i$ to
obtain $G_{j,v\to i}$. The displacement on $i\to v$ is determined given these
scores and the degree tree, so integrating and reversing edges proves \eqref{oneback}.
We can cap each component of $G_{j,v\to i}$ at $\deg(v)-1$ by the original column sums.

For any coefficient $V_{\bar e}$ of $\delta_{j,e}$,
\[
 \delta_{j,e}\cdot V_{\bar e}
   \le E_{j,e}\cdot(V_{\bar e}-\lambda_{j,e})_+
                         +\delta_{j,e}\cdot\lambda_{j,e}.
\]
Apply this in \eqref{defect}, then use \eqref{oneback} and continue.
Thus $J(p_*)\le J(q_m)+\sum_e B_e$, where
\begin{equation}\label{twostars}
\begin{aligned}
 B_e={}&L_{m,e}\cdot K_{\bar e}
       +E_{m,e}\cdot(H_{\bar e}-\lambda_{m,e})_+
       +L_{1,e}\cdot G_{2,\bar e}\\
 &+\one_{\{m=3\}}
       \left[L_{2,e}\cdot G_{3,\bar e}+
                    E_{2,e}\cdot(G_{3,\bar e}-\lambda_{2,e})_+\right].
\end{aligned}
\end{equation}
Omit the last line when $m=2$. All products now use only the two stars meeting
on the edge. The first coefficient $K$ can have either sign.

\subsection{The incidence prices}\label{incidence}
A degree star $A=(i,\mathbf m)$ has center degree $i$ and multiplicities
$m_j$ of neighbor degrees $j$, with $4\le i,j\le8$ and $\sum m_j=i$.
There are $\sum_{i=4}^8\binom{i+4}4=1231$ possibilities.
Let $V(A)$ bound the expected vertex cost of $q_m$. For adjacent stars $A,B$
of center degrees $i,j$, let $D(A,B)$ bound the expectation of $B_e+B_{\bar e}$
minus the opposing probability of $q_m$ on that edge. Choose real prices
$z(A,j)$ for incidences, verifying
\begin{equation}\label{incidencebound}
        z(A,j)+z(B,i)\ge D(A,B),\qquad
        V(A)+\sum_j m_j z(A,j)\le c i/2
\end{equation}
for every allowable pair and every star. On summation the first inequality pays for
the edge terms while the second yields $J(p_*)\le c\,\E\deg(v)/2$.
For each pair of degrees the verifier enumerates both vectors of remaining
multiplicities summing to $i-1,j-1$, adding the specified incidence to obtain
the stars. At equal degrees we check both orientations and the diagonal.
There are $384\,721$ comparisons per endpoint, since the number of
residual vectors at degree $i$ is $\binom{i+3}4$ and we sum the products
of these counts over $4\le i\le j\le8$.

\paragraph{Fractional combination.}
Fix an interval and the shifts \eqref{shifts}. For rule $r$ let
$V_r,D_r$ be the two charges at a given endpoint. Choose weights
$\alpha_r\ge0$ summing to one, common to the entire interval.
Use \eqref{incidencebound} with
\[
             \bar V=\sum_r\alpha_r V_r,\qquad
             \bar D=\sum_r\alpha_r D_r.
\]
Indeed, for each underlying tree law the comparisons all bound the
same $J(p_*)$. Average the inequalities from \eqref{twostars} for that
law, then sum the incidence inequalities. Each endpoint can use its own
prices. Using the same weights at both ends allows the average to commute
with linear interpolation. Different rules may have different worst stars,
so taking this average before maximizing can give a strict improvement.

For example, record 54 uses weights $.90142$ and $.09858$ throughout
$[-1377,-1344]/32768$. For each pair of stars it suffices to cover
$.90142D_1(A,B)+.09858D_2(A,B)$ by a single pair of incidence prices.
These prices need only work for the weighted charge, even if one of
the two separate charges is larger.

The variables $\alpha_r,z(A,j),c$ enter linearly. One can search for
weights and prices on a subset of stars and use the tight constraints to
suggest further comparison tables. For a single rule another procedure
shares deficits between endpoints and adjusts the prices by the current
load per incidence. In the latter procedure we check the final prices
by rounding the first left side in \eqref{incidencebound} down and the
second up. For stored prices we round each upper charge to the next
multiple of $10^{-10}$ by multiplying by $10^{10}$, stepping one
binary64 number upward and taking the ceiling. This covers the rounding
of the product. Weights have denominator $10^5$ and prices denominator
$10^{15}$. We check both inequalities with integers over all stars and
pairs. The verification needs no assumption of optimality.

\section{Continuous Gaussian bounds and their verification}\label{numapp}
This appendix specifies the integrals and error bounds in the upper certificates.
The partial steps are step functions of the scores. Endpoint calculations are
supplemented by bounds on whole intervals, both in the scores and in time.
All truncations have an explicit error or use a one-sided comparison.

\subsection{Coordinates and table order}\label{tables}
At degree $i$ use $T_i=t-s_i$. On a directed edge of degrees $i,j$ write
the scores as $x+T_i,y+T_j$, so $x,y$ are signed depths.
The vertex with $x<0$ is pinned and the one with $x>0$ is free.
Endpoints of cells of zero Gaussian measure can be ignored in integrations.
By \eqref{gstar} the contrast for the indicated neighbor is
\[
           w_{ij}(x,y)=\frac{y+T_j-\rho_{ij}(x+T_i)}{\tau_{ij}}.
\]
Given both scores, the other $n=i-1$ contrasts are independent standard
normals conditioned to sum to $-w_{ij}$. Given only the root score,
all $i$ contrasts are conditioned to sum to zero.
With $Z_l^0$ denoting a contrast in the centered zero-sum vector of length
$n$, the depth for any other slot of degree $l$ is
\begin{equation}\label{corner}
       \rho_{il}(x+T_i)-T_l+\tau_{il}(Z_l^0-w_{ij}(x,y)/n).
\end{equation}
The input probability for this slot is read with the child as tail and the
root as head. Each table decreases in stochastic order in tail depth at fixed
head cell. Expression \eqref{corner} increases with $x$ and decreases with
$y,t$ for every degree. Thus a lower response on a pair of finite cells throughout
a time interval takes $x$ largest, $y$ smallest and $t$ at its left endpoint.
Use the opposite corner for an upper response. Hold the root cell and pin status
fixed in evaluating the limiting corner. This conclusion comes from coupling
the input signs and needs no monotonicity of the neutral probability alone.
For fixed $x,t$ the response increases with the prescribed $w$.
Beyond $|w|=7$ one can use the value at the nearer endpoint in the allowed
direction and a trivial bound otherwise.

Use a square of depths $[-L,L]^2$, $3\le L\le4.5$, with a grid denominator
$P$ a power of two from 16 to 256. In regular graphs $L=4.5$ and the cell
width is $1/P$. In mixed graphs the positive widths are the smaller of $1/16$
and $1,2,4,8$ times $1/P$ on the four ranges separated at $.75,1.5,2.5$.
Truncate at $L$ and reflect. These exact dyadic grids have at most 2304 and
1536 cells per axis respectively. The sign probabilities are nonnegative
multiples of $2^{-20}$, with exact round trips where binary32 storage is used.
The order always refers to $(P,-M)$ for sign probabilities, with $P$ here
distinguished from a grid denominator by its argument or context.

Start the tables with plus probability zero and minus probability
$\one_{\{x\ge0\}}$. This is the first step from all negative.
Keep these values throughout if $x\ge L$ or the head is outside the grid.
For $x<-L$ and head in a finite cell use minus probability zero and a lower
bound on the probability that all other slots are pinned.
These slots send no negative message, so a pinned root will send positive.
For a head cell starting at $y_0$, the standardized cutoff for each other
contrast at the left endpoint is at least
\[
 z=\min_l\left(w_{il}(-L,0)+w_{ij}(-L,y_0)/n\right)
                    \big/\sqrt{(n-1)/n}.
\]
Subtract $10^{-10}$ in the numerator, check $z>1$, and take
$\max(0,1-n\phi(z)/z)$ rounded down, by the union bound and the normal tail estimate.

At a fixed root cell the three products of \eqref{response} are integrated
conditionally as above. For regular degrees, use the lower corner results
directly. For mixed degrees, the first passes take the meet of the incoming
laws over all possible child degrees at every value of the contrast.
Later passes group the degrees into $\{4,5\},\{6\},\{7,8\}$, use each group's own
meet and take a meet after integration over all group multiplicities summing to
$n$. The corners are taken before these envelopes. Each such envelope is
monotone in the contrast, so the procedure can be repeated.

Round increases in $P$ down and decreases in $M$ up, retaining any better old
value by a join. Clipping $M$ to at most $1-P$ is valid since $P$ is already
a lower bound on the plus response. Weaken the new values in each head column
by a running meet starting with the negative-depth tail. Since the old values
had that order they are still dominated. These operations produce partial steps
valid throughout the time interval. The resulting array is used directly in
the regular case and as $a$ of Appendix~\ref{steps} in the mixed case.

For the next two or three proposals the basic estimate mixes two responses,
one with all other degrees equal to the tail degree and one with all equal
to the head degree. In the three-step calculation one may also prescribe
a vector of multiplicities of the other $i-1$ neighbors for each directed
degree pair $(i,j)$. Form the response for that vector by multiplying the
incoming transforms with those multiplicities. Given a probability
coordinate $u$ of the basic estimate and $v$ of this response, use
\[
                \min(1,\max(0,u+g(v-u)/16)).
\]
The integer $-8\le g\le16$ may depend on the stage, pin status and sign.
Round to the dyadic grid, enforce $P+M\le1$, join with the preceding
table and restore the column order. Apply the specified damping.
We check the probabilities, order and exterior values of the resulting
tables. The prescribed multiplicities only guide their construction.
The inequalities use every actual multiset of neighbor degrees. Take $u_j$ from the
lower response to $q_j$ at the actual multiplicities, retaining at least the
preceding response starting with $a$. Monotonicity justifies this retention.
No running meet is needed for $u_j$. Take the upper response to $q_m$ for
the $K,H$ of \eqref{defect}. Outside the square all proposals and lower
responses equal $a$, so displacements vanish. The multiplier arrays, stored
at the receiving star, are trial values in $[0,1]^2$ and vanish outside
the finite square. Their accuracy has no bearing on the proof.

\subsection{The four products for a propagated charge}\label{markedprod}
To evaluate \eqref{oneback}, each product has one slot occupied by a
multiplier. At the two corners the other depths are $y_-$ and $y_+$ with
$y_-\le y\le y_+$ for the actual depth $y$ of that slot. For a root cell of
width $h$, maximum cell width $h_*$ and time interval length $b_t$ use
\[
     y_+-y_-\le\Delta=
           h+.4 b_t+(1.6h+1.8 h_*+.64 b_t)/n+10^{-9}
\]
by \eqref{corner}, since $\rho>.65,\ \tau<1,\ \rho/\tau<1.6,\ 1/\tau<1.8$,
and $(1-\rho)/\tau<.64$ in the mixed range.
The padding permits taking the computed binary64 value as an exact upper bound.
For the three factors of \eqref{envelope} take respectively
\[
 1-P_a(y_+),\qquad 1-M_{q_{j-1}}(y_-),\qquad
 1-P_a(y_+)-M_{q_{j-1}}(y_+-\Delta).
\]
Here the head cell is held fixed and the subscripts specify the incoming table.
They are upper bounds by monotonicity in tail depth. The last lies in $[0,1]$
since $P_a\le P_{q_{j-1}}$ at the same depth.
In the marked slot take the maximum multiplier over all cells reached by the
same enlargement $\Delta$ in the appropriate direction, including the exterior.
Use the low corner for $\lambda_P B$ and the high corner for the other three
terms of Appendix~\ref{movecharge}, taking the maximum of the required
nonnegative coefficient in each case. At a pin only $\lambda_P B$ is used.
For the simpler two-step estimate use the respective first and second factors
and the larger multiplier at free vertices.

Each enlarged multiplier step vanishes at both infinities.
Divide it by a common power of two $s\le64$ at least as large as its total
upward variation, checked directly. It then equals a difference of two
increasing functions in $[0,1]$. It is a convex mixture of interval indicators
by allocating upward jumps to later downward jumps, assigning missing mass to
the empty set. All these probabilities are exact binary fractions.
In the Fourier calculation below, carry a product and the sum of products with
one factor replaced by this scaled multiplier. Adjoining factor $f$ with
replacement $g$ changes $(a,h)$ to $(af,hf+ag)$ at each frequency.
Divide the sum by $n$ before inversion, then restore $ns$. For $|w|>7$
the normalized sum can be bounded above by one. With three steps, add
the two bounds for each coordinate before capping at $n$ as in
Appendix~\ref{movecharge}.

\subsection{Conditional products by Fourier series}\label{fourier}
For $3\le n\le14$ the integral needed for each product is
\[
 F(w)=\E\left[\prod_{j=1}^n g_j(Z_j)\ \middle|\ \sum_j Z_j=-w\right]
\]
for independent standard normals. Every factor is a mixture of interval
indicators, allowing infinite endpoints and the empty set. This holds for
monotone $[0,1]$-valued steps. For $1-P-M$ take a uniform $u\in(0,1)$.
The inequalities $u>P$ and $u\le1-M$ give an intersection of opposite
half-lines and have joint probability $1-P-M$. The same proof applies to the
shifted factor in Appendix~\ref{markedprod}. The normalized marked sums
are averages of products of this form.

Set $D_n(w)=\phi(w/\sqrt n)/\sqrt n$, $\omega_k=2\pi k/32$, and
$A_j(k)=\int g_j(z)\phi(z)e^{\mathrm i\omega_k z}\,dz$.
The numerator $D_n(w)F(w)$ is a convolution density at $-w$.
Periodize it with period 32. Its Fourier series is
\begin{equation}\label{fourierexpr}
              \frac1{32}\sum_{k\in\mathbb Z} e^{\mathrm i\omega_k w}
                                                   \prod_j A_j(k).
\end{equation}
This follows by Fubini, continuity by convolution and absolute convergence as below.
For $|w|\le7$ noncentral translates are bounded by
$\sum_{l\ge1}2\exp(-(32l-7)^2/(2n))$, below $3\cdot10^{-17}$ for $n\le8$
and $5\cdot10^{-10}$ for the whole range.
For an interval indicator times $\phi$ the total variation is at most
$2\phi(0)$. The same holds for any mixture.
Integration by parts gives $|A_j(k)|\le a_k=\min(1,.8001/|\omega_k|)$
with $a_0=1$. The integral test bounds the tail after modes $|k|\le K$ by
\begin{equation}\label{trunctail}
                  T(n,K)=\frac{.8001}{\pi(n-1)}
                    \left(\frac{.8001}{\omega_K}\right)^{n-1}.
\end{equation}

\paragraph{Coefficient evaluation.}
Compute the coefficients of a single monotone factor first, using
$K=512$. Truncate the normal at $\pm9$, costing below $10^{-15}$.
On each cell of spacing $1/128$ interpolate only the smooth function
$\phi(z)e^{\mathrm i\omega_k z}$ on the 16 consecutive lattice sites
numbered $-7,\ldots,8$ relative to the left endpoint.
Integrate its interpolant against the step function on that cell.
A jump of size $d$ at fraction $v$ contributes $d\int_v^1 L_j(u)\,du$
to the weight on node $j$, in addition to the initial value times
$\int_0^1 L_j(u)\,du$, for the Lagrange basis $L_j$.
Multiply accumulated nodal weights by the mesh spacing and the normal density.
A positive-sign transform of length 4096, with indices modulo 4096,
then gives all the coefficients used in \eqref{fourierexpr}.

The sixteenth derivative has modulus at most $\phi(0)(|\omega_k|+4)^{16}$
by Fourier inversion and the triangle inequality for the sixteenth moment norm
of a standard normal, whose sixteenth moment is $15!!<4^{16}$.
Pairing the nodes equidistant from the midpoint bounds the product of their
distances divided by $16!$ on a unit cell by
$\prod_{i=1}^{8}(i-1/2)^2/16!=\binom{16}{8}2^{-32}<.0000031$.
For complex values project onto the direction of the error at the evaluation
point before applying the real interpolation bound. Thus the absolute error
per coefficient, including the arithmetic discussed below, is at most
\[
          B_k=18\cdot .4001\cdot .0000031
                    \left(\frac{|\omega_k|+4}{128}\right)^{16}+3\cdot10^{-10}.
\]
Define for $3\le n\le8$
\[
 D_n^*=\frac{2}{32}\sum_{k=0}^{512} n B_k(a_k+B_k)^{n-1}
                           +T(n,512)+2\cdot10^{-10}.
\]
This counts the zero frequency twice for convenience.

The factors can require the difference of two monotone coefficient arrays.
In particular the code integrates $1-P$ as the unrestricted coefficient minus
that for $P$, and $1-P-M$ as that for $1-M$ minus that for $P$.
When the neutral factor is shifted, the unrestricted coefficient used in the
first subtraction cancels on adding the shifted $1-M$ and subtracting one,
with at most $10^{-14}$ further error per mode. Thus $2.01 B_k$ covers all factors.
Since $B_k/a_k<.00014$ on the grid, the resulting product error
$n(2.01 B_k)(a_k+2.01 B_k)^{n-1}$ is at most $2.02$ times the original
product error through length eight. For $9\le n\le14$ compare with length eight,
using $a_k\le1$ and $n/8\le1.75$, to obtain a factor below four. The omitted
tail decreases. Use the density allowance
\begin{equation}\label{freqerr}
       \mathcal D_n=
       \begin{cases}3D_n^*+2\cdot10^{-10}&n\le8,\\
                     6D_8^*+2\cdot10^{-10}&9\le n\le14 .
       \end{cases}
\end{equation}
The same estimates hold for the mean of marked products.
For evaluation at sum zero the direct sum with this error is divided by
$D_n(0)$ in interval arithmetic. The shorter quadrature in
Appendix~\ref{quadrature} uses $K=256,128,64$ in degrees four, five and at
least six, respectively, and adds $T(n,K)+2\cdot10^{-10}$ in density.

\subsection{Elementary enclosures and arithmetic costs}\label{rounding}
Use IEEE binary64 with correctly rounded basic operations and square root,
round to nearest, no contraction or reassociation, and assertions enabled.
Endpoint arithmetic expands by adjacent floating-point numbers.
In the lower test dyadic powers are taken by repeated square roots and
multiplication. For the logarithm normalize the mantissa to $1\le m<2$ and
use $2\operatorname{atanh}((m-1)/(m+1))$ through the term of degree 33.
The remaining tail is at most $2(1/3)^{35}/(35(1-1/9))<2^{-59}$.
The same series at $1/3$ checks the fixed enclosure of $\log2$.
For the upper test Machin's formula
$\pi=16\arctan(1/5)-4\arctan(1/239)$ uses a fixed-point scale $2^{90}$
through denominator 51. Truncating each term costs at most one unit,
and 5000 units cover all those errors and both alternating remainders.
The Gaussian density uses the exponential series through degree 20 at
$x/64$ with error at most $4\cdot10^{-20}$ for $-41\le x\le6$,
then six squarings. Below $-40$ the exponential is bounded by $5\cdot10^{-18}$.

For unrounded linear combinations use $u=2^{-53}$.
Along at most $k$ basic operations per summand, the rounding error is bounded
by $ku/(1-ku)$ times the sum of absolute contributions, by multiplying the
individual relative-error factors. Negligible underflows may be covered by
$10^{-150}$ in the following estimates.
\begin{itemize}
\item Geometry constants used for jumps are midpoints of intervals of width
below $10^{-13}$. Score cell endpoints and midpoints are dyadic.
At integration nodes the extra offsets are accurate to $10^{-12}$.
In the mixed range the coefficients of depth are bounded by 1.6 and 1.8,
and the arguments have magnitude below ten before multiplication.
In the regular range use $|x|,|y|\le4.5$, $|t|\le1$ and $\tau\ge.5$
in $(y+(1-\rho)t-\rho x)/\tau$.
The jump and sum arguments have errors below $5\cdot10^{-12}$.
A step of variation one with horizontal error $\epsilon$ lies between its
two translates by $\pm\epsilon$. The same holds after taking envelopes,
even when nearly coincident jumps are interchanged.
Thus the integral error from positions is at most $2\epsilon\phi(0)$.
\item The sum of absolute polynomial coefficients over all 16 Lagrange
basis polynomials is checked below 40 using integer numerators and
denominators below $2^{52}$ in magnitude. The antiderivative evaluations
use at most 36 operations along each term with arguments in $[0,1]$,
giving a sum of absolute errors below $2\cdot10^{-13}$ per argument.
The jumps and running values are exact binary fractions.
For each degree the spacing of contrast jumps is at least $1/256$,
so there are at most four per integration cell even allowing rounding.
At most five grids contribute to an envelope. Over all cells the complete-cell
terms have total absolute contribution at most $18\cdot40$ after multiplication
by the spacing, and partial corrections at most $80/128$.
The complete-cell basis evaluations therefore cost less than $4\cdot10^{-12}$.
Each node receives at most 16 complete-cell terms. For partial terms one can
first sum within each contributing cell or allow $16\cdot20$ successive
additions directly. Using total jump variation at most one for each monotone
calculation and density enclosures of width below $5\cdot10^{-14}$ gives
an error below $6\cdot10^{-11}$ in the one-norm of the weights after density
multiplication.
\item The one-norm of the weights is below 45. Indeed the largest density
on each lattice stencil sums, after multiplication by the spacing, to at
most $1+20\phi(0)/128<1.07$ by monotonicity on either side of the mode.
Multiply by 40 and add $80\phi(0)/128$ for partial corrections.
The transforms use exact bit reversal and radix-two butterflies.
Real and imaginary parts of the roots of unity have enclosures of width
below $5\cdot10^{-14}$ from the degree-26 cosine polynomial on the first
quadrant, with remainder at most $1.58^{28}/28!<10^{-21}$.
Each butterfly therefore adds error below $10^{-13}$ times the sum of the
two input moduli, including its multiplications and additions.
The error at one output is bounded by $((1+10^{-13})^{12}-1)$ times
the input one-norm by induction over the stages. For the forward transform
this is below $6\cdot10^{-11}$. These allowances fit the $3\cdot10^{-10}$
in $B_k$.
\item Stored mode values have moduli at most $1.00001$. At most 14 complex
multiplications are needed in a product, each with absolute error below
$10^{-15}$ times the product of moduli. For normalized marked sums of at
most seven terms the error in formation is below $10^{-13}$ per mode.
The inverse transform uses product coefficients of total one-norm below 1100.
The butterfly error divided by 32 is below $5\cdot10^{-11}$ in density.
At sum zero the direct sum with 512 additions costs less than $3\cdot10^{-12}$.
The final allowances in \eqref{freqerr} cover these errors and noncentral translates.
\end{itemize}

\subsection{Inverting at nonzero sums}\label{inverse}
We record derivative bounds for moving the jumps of the factors, also
needed in quadrature. For independent normals conditioned on a fixed sum,
let the thresholds translate with absolute speed at most $v$.
Products of $n$ half-line factors have first and second derivative bounds
$A_n v,B_n v^2$, where, locally in these formulas,
\[
 \sigma_n=\sqrt{(n-1)/n},\qquad A_n=\frac{.4n}{\sigma_n},\qquad
 B_n=\frac{.243n}{\sigma_n^2}
                      +\frac{.4^2n^2}{\sigma_n\sigma_{n-1}} .
\]
For the first derivative integrate each jump against its marginal.
For a second derivative the marginal density derivative is bounded by
$.243/\sigma_n^2$. Conditional on the jumping coordinate the centered
thresholds of the remaining factors have speed at most $vn/(n-1)$,
and their conditional marginal standard deviation is $\sigma_{n-1}$.
Apply the first derivative bound to these factors. For intervals allow
two endpoints per derivative, giving factors two and four respectively.
These bounds pass to mixtures. One may smooth the thresholds by small
independent translations, apply the derivative arguments to the smooth
products, and pass their Taylor inequalities to the limit by continuity
of the individual coordinate laws.

For regular graphs use the positive transform of length 4096 on the
products of \eqref{fourierexpr}, with conjugate negative frequencies and
zeroes in unused positions. The sum argument spacing is $1/128$.
On $[-7,7]$ the denominator $D_n(w)$ exceeds $.00005$ and is enclosed
at the nodes to width below $10^{-12}$. Divide the numerator by the lower
endpoint with allowance $(\mathcal D_n+2\cdot10^{-12})$ divided by that same
endpoint, using $0\le D_n(w)F(w)\le D_n(w)$.
For varying $w$ the speed of the jumps after centering is $1/n$,
so the second derivative is bounded by $.41$ for half-lines and $1.64$
for intervals. Linear interpolation adds the corresponding bound times
$1/(8\cdot128^2)$ and $2\cdot10^{-10}$ for arithmetic and positions.

In mixed degrees a shorter transform interpolates the numerator first.
For $3\le n\le7$ take
\[
             K_n=512/2^{\min(3,n-3)},\qquad S_n=64/2^{\min(3,n-3)}.
\]
Use frequencies through $K_n$, transform length $32S_n$ and four consecutive
nodes spaced $1/S_n$, one beyond each end of the interpolation cell.
The exact truncated trigonometric polynomial has fourth derivative bounded
by $2\sum_{k=1}^{K_n}\omega_k^4 a_k^n/32$.
The product of node distances gives error at most this bound times
$(9/16)/(24 S_n^4)$. The absolute interpolation weights sum to at most
$5/4$, since the two negative weights sum to $-x(1-x)/2$ for cell
fraction $x$. The product error allowance in \eqref{freqerr} already
covers this factor since $1.25\cdot2.02<3$. Add $T(n,K_n)$, the fourth
derivative error and $5\cdot10^{-10}$ in density to $\mathcal D_n$.

The derivative in the position variable has magnitude at most
$2\sum_{k=1}^{512}|\omega_k|a_k^3/32<1$.
The normal denominator has relative derivative at most $7/3$. Its reciprocal uses the exponential
calculation below and $\sqrt n/\phi(0)$ enclosed to $10^{-12}$. The four
numerator values before division are bounded by one in magnitude. Each
unscaled weight uses at most ten operations on cell fractions with intermediate
numerator at most six. Even $10^{-12}$ absolute error per unscaled weight
is covered by the extra density allowance. Each total density error here
is below $.00004$, with denominator above $.00005$, so the estimated ratio
before adding the error lies between $-1$ and two. The further allowance
$5\cdot10^{-10}$ after division covers relative errors and clipping arithmetic.
These estimates apply also to the normalized marked sums, without any need
for monotonicity of the multiplier.

\subsection{Vertex and edge integration}\label{quadrature}
At each endpoint of a time interval evaluate $J(q_m)$ or its regular
counterpart with the same table in relative coordinates.
For the vertex term, integrate in root depth $x$ on each cell with weight
$\phi(x+T_i)$. A tail allowance for either score at degree $i$ is
\begin{equation}\label{normalout}
        H_i=\frac{\phi(L-T_i)}{L-T_i}+\frac{\phi(L+T_i)}{L+T_i}.
\end{equation}
The composite midpoint rule with physical subpanel width $b=1/(P\cdot
\text{panels})$ has vertex error within the grid at most
\[
      \frac{L b^2}{24}
        \big(.4\cdot7 B_i v^2+.486\cdot5 A_i v+.8\big),
                  \qquad v=\max_j\rho_{ij}/\tau_{ij}.
\]
This follows by differentiating the density times the price on either half
of the grid. The first-derivative multipliers for the two halves add to
$1+1+1+2=5$ and the second-derivative multipliers add to $1+1+1+4=7$.
The price lies in $[0,1]$.

With a negative panel parameter the mixed calculation uses two-point
Gaussian quadrature with the absolute panel count per cell.
In degree four double the count as needed for widths at most $1/64$.
Set $c_0,\ldots,c_4=(.4,.243,.4,.64,1.2)$, bounding the absolute
derivatives of $\phi$ from order zero through four. For the first derivative use
$\phi(1)$ and for orders two through four use absolute normal moments in
Fourier inversion. For $r\le\min(4,n-1)$ define $D(n,0)=1$ and
\[
 D(n,r)=n\sum_{l=0}^{r-1}\binom{r-1}{l}
  c_l \sigma_n^{-l-1}\left(\frac{n}{n-1}\right)^{r-l-1}
           D(n-1,r-l-1).
\]
This bounds the derivative of order $r$ for a product of half-line factors
at speed one. Fix the coordinate in the first derivative at its threshold
and differentiate the density times the remaining product another $r-1$
times as in Appendix~\ref{inverse}. For intervals allow the factor $2^r$.
The same smoothing argument justifies the estimate up to the last order,
using the bound one at order zero even for the final one-variable product.

With $r=\min(4,i-1)$ bound the derivative of order $r$ of the whole integrand
on each cell by
\[
   \sum_{j=0}^r\binom rj c_{r-j} v^j D(i,j)
      \begin{cases}1&j=0,\\ 2+2^j&j>0.\end{cases}
\]
On a subpanel of width $b$ multiply this by $b^4/4320$ for the error in
the mean when $r=4$, by integrating the Hermite interpolation remainder
at the two Gaussian nodes. At $r=3$ the quadratic Taylor polynomial at
the midpoint integrates exactly and the two absolute remainders give
$b^3(1/32+(1/\sqrt{12})^3)/6<b^3/100$. Multiply by panel lengths and sum.
For either vertex rule we use the conditional enclosures above, add
$2\cdot10^{-10}$ before clipping the price to $[0,1]$, then add \eqref{normalout}
and $10^{-8}$ for accumulation. There are at most $2LP\cdot16$
nonnegative terms in the midpoint rule and no more in the two-point rows
used here, with sum at most two.

\paragraph{Edge probabilities.}
We integrate the opposing probabilities on the finite square, discarding the
nonpositive contribution to $J$ from the rest of the plane.
Use three Gaussian nodes in each coordinate of a rectangle with widths at
most $h=1/16$. On the unit interval the squared monic cubic having those
roots integrates to $1/2800$. The one-dimensional error in the mean is thus
at most $h^6/(720\cdot2800)$ times the maximum sixth derivative by Hermite
interpolation. Either pure sixth derivative of the bivariate density is at
most $15\cdot .4^2/\sigma_{ij}^7$ by writing a marginal times a conditional
density and using the sixth normal moment in Fourier inversion. Hence the
tensor rule has error at most
\[
               2\cdot15\cdot .4^2 h^6/(720\cdot2800\,\sigma_{ij}^7)
                         <1.9\cdot10^{-11}
\]
per unit area, since $\sigma_{ij}\ge.5$.

The unit-interval nodes $1/2,1/2\pm\sqrt{3/20}$, normalized weights
$8/18,5/18,5/18$ and $1/(2\pi)$ have errors below $10^{-16}$.
Both scores have magnitude at most 5.5. The standardized residual
$(Y-\rho X)/\sigma$ has magnitude below 21, or below 19 in mixed degrees
using $|\rho T_i-T_j|<.9$. Substituting parameter errors below $10^{-13}$
and score argument errors below $3\cdot10^{-15}$ gives residual error below
$6\cdot10^{-12}$ and exponent error below $1.5\cdot10^{-10}$.
For nonnegative exponent $a<200$ (checked), expand $\exp(-a/256)$ through
degree 17 with remainder at most $.782^{18}/18!$, then square eight times.
The arithmetic bound with 55 operations and sum of magnitudes at most
$\exp(.782)$ gives absolute error below $1.5\cdot10^{-14}$ before squaring.
Since the value exceeds $.45$, raising to power 256 including the squarings
costs relative error below $10^{-11}$. Thus the positive sums for one cell
have relative error below $2\cdot10^{-10}$ in computing the quadrature.
Together with the integration error on area at most 81 the sum of absolute
mass errors is below $2\cdot10^{-9}$. The opposing credit uses allowance
$10^{-7}$, enough also for at most $2304^2$ additions.
In regular degrees we use symmetry to integrate one orientation and double
after the allowance.

\subsection{Between thresholds}\label{time}
For the comparison table held fixed in relative coordinates, bound
the second derivative of the \emph{full} integrated price per edge.
For the vertex term, at fixed relative root depth the child thresholds have
speed at most $z=\max_j(1-\rho_{ij})/\tau_{ij}$. The three factors of the free
price give first and second derivative bounds $4A_i z$ and $6B_i z^2$.
The integrals of the absolute derivatives of the normal density are at most
$.8$ and $1.415$, by the first absolute moment and Cauchy--Schwarz on
$X^2-1$. The sum of the two opposing probabilities is at most one.
On the whole plane, simultaneous translation of the two scores gives an
absolute integral of the second density derivative at most
$2\sqrt2/(1+\rho_{ij})$, by the same estimate in the sum coordinate.
Thus the second derivative of the price per edge is bounded by the maximum over
degrees $i$ of
\[
             \frac2i(6B_i z^2+6.4 A_i z+1.415)+1.72
\]
in mixed degrees. Here $2.83/(1+\rho_{ij})<1.72$.
For the regular calculation use $2.83/(1+\rho_{ii})$ in place of $1.72$.
Multiply by the squared interval length $b_t^2$ divided by eight for the
chord error. The endpoint comparison may use different incidence prices
at opposite ends, since each bounds the actual integrated price for
every underlying law.

For \eqref{twostars} use constant bounds on the displacements and coefficients
on each rectangle valid on the entire time interval. Integrate with masses at the
middle time. If the midpoint scores in the rectangle are $X,Y$ and the widths
are $a,b$, the log density can change anywhere in this cell under the time shift
by at most
\[
            \epsilon=\big(|X+Y|+(a+b)/2+b_t\big)b_t/(2(1+\rho_{ij})),
\]
by integrating the derivative $-(X+Y)/(1+\rho_{ij})$.
Add $10^{-10}$ to $\epsilon$ and check $\epsilon<1/2$.
Replace each signed upper coefficient $v$ by
$v+|v|(\epsilon/(1-\epsilon)+10^{-10})$ since $e^\epsilon\le1/(1-\epsilon)$.
The displacements are nonnegative. This gives fixed charges at both
endpoints, so the chord error applies only to $J(q_m)$.

\subsection{Compressing the edge integrals}\label{tiles}
The terms of \eqref{twostars} separate into products of a column of
displacements at one star and a column of bounds at the other.
There are six products per direction for two steps and ten for three.
Group consecutive score cells into rectangular tiles, using the same middle-time
mass $m_e$ for a cell $e$ at both ends by putting the pair in canonical order.
For column $a$ and tile $U$ use
\[
  P_U(a)=\frac{\sum_{e\in U}m_e a_e}{\sqrt{\sum_{e\in U}m_e}},
       \qquad R(a)^2=\sum_e m_e a_e^2-\sum_U P_U(a)^2 .
\]
Orthogonal projection onto functions constant on each tile gives
\[
           \sum_e m_e a_e b_e\le\sum_U P_U(a)P_U(b)+R(a)R(b)
\]
by Cauchy--Schwarz, also for signed columns. Transpose the square of tiles for
the opposite endpoint. This saves most of the cost of checking all pairs
of stars at the finest score resolution.

Here are arithmetic details for the stored masses. The block parameter
is at most 32, so a tile contains at most $128^2$ cells. There are at most
$128^2$ tiles, checked directly. Every stored mass exceeds $10^{-100}$.
\begin{itemize}
\item Displacements are exact binary fractions in $[0,1]$.
For the other columns regard the padded corner and integral bounds as exact.
Rounding in clipping, adding contributions, restoring the factor $ns$ and
applying the density expansion costs below $10^{-10}$ in each final column.
Here $n\le7$, $s\le64$, each $G$ is capped at $n$ and the density denominator
is above $1/2$. Allow 60 operations on values of magnitude at most 896
with the final density factor at most $2+10^{-10}$.
\item For the stored masses, the error in $P_U(a)$ is at most
$10^{-11}(\sum_{e\in U}m_e a_e^2)^{1/2}$. Apply the linear
combination estimate of Appendix~\ref{rounding} and Cauchy--Schwarz to the
numerator and the positive sum bound to the denominator. The positive
squared norm is accumulated over at most $1536\cdot128$ groups, each of at
most 128 cells, with relative error below $3\cdot10^{-11}$.
The computed sum of squares of tile coefficients has absolute error below
$3\cdot10^{-11}$ times the squared norm. Flooring a negative difference at
zero is safe. Adding $2\cdot10^{-10}$ times the computed squared norm plus
$2\cdot10^{-16}$ before taking the square root suffices also for rounding
of that root.
\item For three steps the absolute coefficient bounds after density correction
sum per direction to at most
$2.00001(6\cdot7+2\cdot1.5+2\cdot2)<99$.
The mass sum is at most $1+2\cdot10^{-9}$. Thus the sum of absolute projected
products with both directions is below 199 by Cauchy--Schwarz.
With at most $20\cdot16384+100$ operations per summand, the projection and
dot product errors, including the individual column errors above, cost below
$2\cdot10^{-7}$. Charge the mass errors to the original sum before projection,
whose integrand is bounded by 198 in magnitude. The additive $3\cdot10^{-6}$
per edge in the code covers both errors. With two steps the corresponding
coefficient bound is $2.00001(2\cdot7+2\cdot1.5+2\cdot2)<43$,
and $2\cdot10^{-6}$ suffices.
\end{itemize}
At each endpoint subtract the opposing credit. This gives the charges
for \eqref{incidencebound} before the refinements below.

\subsection{Refining the endpoint charges}\label{refineprice}

We keep the same comparison tables and quadrature nodes. The following
estimates reduce the error terms in the mixed calculation. Suppose a
vertex of degree $i$ saves at least $a_i$ and every edge saves at least
$b$. Subtract $b/2$ from each incidence price. The first inequality of
\eqref{incidencebound} still holds, and the normalized load of each star
of degree $i$ drops by at least
\[
                        \delta_i=2a_i/i+b .
\]
For mixtures, average the savings with the same weights as the charges.
Thus a common endpoint bound drops by at least $\min_i\delta_i$.
If the original maximum load per edge in degree $i$ is $Z_i$, we can
instead use $\max_i(Z_i-\delta_i)$. This keeps the saving attached to
the degree that incurred the charge.

\paragraph{Exterior scores.}
Write $m(y)=\phi(y)/y$ for $y>0$. When the root score $X$ is outside
the grid, the head of every incoming message is outside the grid.
By Appendix~\ref{tables}, such a message is negative exactly when its
sender is free and can never be positive. For $X\ge T_i+L$ the root is
free and has no conflict. For $X<T_i-L$ a conflict requires a free
neighbor. Given $X$, a neighbor of degree $j$ has a normal score of
mean $\rho_{ij}X$ and variance $1-\rho_{ij}^2$. Put
\[
 y_{ij}=\frac{T_j+\rho_{ij}(L-T_i)}{\sqrt{1-\rho_{ij}^2}},
 \qquad R_i=\min\{1,i\max_j m(y_{ij})\},
\]
using $R_i=1$ if any argument is nonpositive. By the union bound the
lower exterior costs at most $R_i m(L-T_i)$. We can therefore subtract
$m(L+T_i)+(1-R_i)m(L-T_i)$ from \eqref{normalout}.

\paragraph{Vertex panels.}
For two-point quadrature use the recurrence of Appendix~\ref{quadrature}
with the sharper constants
\[
 (.398943,.241980,.398943,.636630,1.196830).
\]
They dominate $\phi(0),\phi(1),\phi(0),2/\pi,3\phi(0)$, respectively.
In the derivative of the whole integrand the factor multiplying
$v^jD(i,j)$ for $j>0$ can be reduced from $2+2^j$ to $2+2^{j-1}$
on free panels and to one on pinned panels.

Indeed the pinned price involves only one half-line product. For the
neutral product at a free vertex use a mixture of intervals as in
Appendix~\ref{markedprod}. As the root depth moves within its cell,
all contrast cutoffs move in the same direction. In the first derivative
the total entering flux and the total leaving flux are each bounded by
$vD(i,1)$. Their difference in absolute value satisfies the same bound.
For order $r\ge2$ fix either boundary of the first differentiated slot.
Centering the other coordinates adds the speed of that boundary divided
by $i-1$ to their cutoff speeds, preserving the common sign. For the
remaining product the derivative order is at most $r-1$. Inductively its
extra factor is at most $2^{r-2}$, including order zero. The two boundary
choices give at most $2^{r-1}$. The other two products in the free price
are half-line products. This proves the claimed factors.

For the outer density derivative of order $l$ on a panel, let $[a,b]$
be the range of $|x+T_i|$ there. We can further limit its bound to
$\phi(a)\max_{[a,b]}|H_l|$ for the probabilists' Hermite polynomial $H_l$.
For $l\le4$ check the endpoints and, when included, $1$ for $H_3$ and
$\sqrt3$ for $H_4$. If $C_-$ bounds the original derivative allowance
from below and $C_+$ bounds the new one from above, a panel of length
$h$ saves at least
\[
       \frac{h^{r+1}}{K_r}\max\{0,C_--C_+\},
       \qquad K_3=100,\quad K_4=4320 .
\]
Each panel may retain its original estimate. For $C_-$ the program
reduces the five original constants by $10^{-12}$ and rounds radicals
down in positive factors. The added $10^{-10}$ in the original speed
exceeds the parameter error. Midpoint rows receive no panel saving.

\paragraph{Edge allowances.}
The following amounts are in units of $10^{-9}$ per edge, including the
100 units deducted from the opposing credit. The two products in that
credit and their sum are exact on the dyadic lattice. The cell mass error
costs at most two units and the positive sum uses at most $1536^2$
additions. Ten units suffice for the credit. Allow one further unit for
rounding in applying the final pads and combining charges of magnitude
below 500. With the projection estimates of Appendix~\ref{tiles} we get
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
& Two steps & Three steps & Three steps, $P=256$\\
\midrule
Original allowance & 2100 & 3100 & 3100\\
Projection arithmetic & 100 & 200 & 35\\
Mass errors in correction & $86\cdot2$ & $198\cdot2$ & $198\cdot .23$\\
Credit and final rounding & 11 & 11 & 11\\
Saving used & 1800 & 2480 & 3000\\
\bottomrule
\end{tabular}
\end{center}
For two steps the absolute projected products sum to less than 87.
The same bound for residual products follows by Cauchy--Schwarz with
the padded norms. Using $12\cdot16384+100$ operations per term and the
column errors in Appendix~\ref{tiles} gives the stated 100 units.

For the last column the cell widths are at most $1/32$. In the tensor
quadrature estimate put
\[
 q=\frac{81\cdot2\cdot15\cdot .4^2\cdot2^7}{720\cdot2800\cdot32^6}.
\]
Then $q+(1+q)2\cdot10^{-10}<2.3\cdot10^{-10}$. To check the
35 units, the perturbation of the projected dot products is at most
$199((1+10^{-11})^2-1)<5\cdot10^{-9}$ by the tile error bound.
The padded residual squares are at most
$(1+10^{-8})\|a\|^2+10^{-14}$ by the two squared norm estimates in
Appendix~\ref{tiles}, with the norm taken with the stored masses.
Thus each padded residual is at most $(1+10^{-8})\|a\|+10^{-7}$.
The absolute projected products and residual products each sum to
less than 200 using the same column bounds and twenty terms.
For $N=20\cdot16384+100$, summation costs at most
$400N/(2^{53}-N)<15\cdot10^{-9}$. Before projection the twenty
coefficient errors cost less than $3\cdot10^{-9}$ since each
displacement is at most one. These bounds fit within the stated budget.

\paragraph{Rounding the savings.}
The program \texttt{mixed/savings.py} uses directed integer rounding
at scale $10^{21}$, with integer square roots and a rational enclosure
of $\pi$ from Machin's formula. For $|x|\le6$ it sums the positive
series for $\exp(x^2/128)$ through term 18. The omitted sum is at most
term 18 divided by 56 by the ratio bound $1/57$. Invert and square
six times to obtain the exponential in $\phi(x)$. In the union bound
round $y_{ij}$ down to a multiple of $1/32768$ and cap it at six,
using the trivial bound for a zero argument. Round each component of
$\delta_i$ down to units of $10^{-12}$ per edge and round the weighted
sum down again.

\subsection{One-sided interpolation of the price}\label{chords}

Only a lower bound on the second derivative is needed for an upper
bound by a chord with an error term. Write $w$ for the physical width
of a record, $u\in[0,1]$ for relative time and $a,b$ for its endpoint
bounds per edge after the savings. Suppose the integrated comparison
price per edge has second derivative at least $-M$. The corrections
in \eqref{twostars} are uniform in time by Appendix~\ref{time}.
Convexity after adding a quadratic gives the upper bound
\begin{equation}\label{pricechord}
 (1-u)a+ub+4e u(1-u),\qquad e=Mw^2/8 .
\end{equation}
This applies to each comparison and hence to their fixed mixture.
We never differentiate the limiting price. Let $l$ be the left endpoint in units of $1/32768$. We prove that the following choices suffice.
\[
 M=\begin{cases}
 2.30& l<-3456,\\
 1.90& -3456\le l<-1920,\\
 1.80& l\ge-1920.
 \end{cases}
\]

\paragraph{Motion of the two sign boundaries.}
Fix the relative root depth and an independent uniform variable for
each incoming message. By the column order the sign in slot $j$ is
positive below a contrast cutoff $p_j$, neutral up to $m_j\ge p_j$
and negative above it. At degree $i$ the two cutoffs translate with
the same speed $v_j=(1-\rho_{ih})/\tau_{ih}$ for a child of degree $h$.
Let $z_i$ be the maximum of these speeds over $h$.
For a free root write $F$ for the conditional conflict probability.
With $\phi_\sigma$ the centered normal density of standard deviation
$\sigma$, slot $j$ contributes to $F'$ the quantity
\[
 v_j\big(\phi_{\sigma_i}(p_j)P_j-\phi_{\sigma_i}(m_j)Q_j\big).
\]
Here $P_j$ is the probability of a negative and no positive among
the other slots given the first boundary, and $Q_j$ that of a positive
and no negative given the second. For a pinned root only the second
term occurs, with the event of no other negative. These formulas follow
by integrating across each moving boundary. Distinct slots have a
nonsingular two-coordinate marginal, so simultaneous crossings contribute
only second-order error. At coincident cutoffs telescope through the
neutral state. Infinite cutoffs have zero flux. Smoothing by independent
small translations of the cutoff pairs gives the same inequalities in
the limit.

On differentiating again, the density terms alone give
\[
 v_j^2\big(\phi'_{\sigma_i}(p_j)P_j-\phi'_{\sigma_i}(m_j)Q_j\big).
\]
A negative contribution from the first requires $p_j>0$, and one
from the second requires $m_j<0$. Since $p_j\le m_j$, at most one
can occur. We retain both derivatives of conditional probabilities.

\paragraph{Bounding the boundary sums.}
For $n$ zero-sum normal coordinates with cutoff speeds in $[0,z]$,
put $L_3=1$, $D_3=2$ and for $n>3$ put
\[
 L_n=\min\{1,.486\sqrt{(n-1)/(n-3)}\},\qquad
 D_n=\min\{2,.779\sqrt{(n-1)/(n-3)}\}.
\]
The sum of positive-cutoff fluxes requiring no other positive is at
most $L_n A_n z$, and likewise with signs reversed. The absolute rate
of the event of no positive and some negative is at most $D_n A_n z$.
Indeed it loses at a positive cutoff when no other positive and some
negative occur, and at a negative cutoff when all other slots are
neutral. The event of no negative and some positive has the same bound. Counting boundaries
gives the factors 1 and 2 directly.

For the improvement choose three slots. Their joint density equals the
independent product times
\[
 \sqrt{n/(n-3)}\exp\left(-\frac{(Z_1+Z_2+Z_3)^2}{2(n-3)}\right)
\]
by conditioning on the total sum. This formula applies on each
coordinate boundary as well. Drop the exponential and the conditions
on omitted slots. In the independent triple put $a_j=\Phi(p_j)$,
$b_j=\Phi(-m_j)$, $q_j=1-a_j$, $c_j=1-a_j-b_j$ and
$I(s)=\phi(\Phi^{-1}(s))/\phi(0)$, extended continuously.
For the three cyclic orders $(j,k,l)$ of the chosen slots we use
\[
 U=\tfrac13\sum_j I(a_j)q_kq_l\le .486,\qquad
 U+\tfrac13\sum_j I(b_j)c_kc_l\le .779.
\]
The first term drops the requirement of another negative. The second
retains both neutrality conditions. Averaging over triples counts each
slot with frequency $3/n$. Multiplying by the density ratio and converting
to the bound $.4/\sigma_n$ gives the asserted factors.

To check these estimates, observe that $I'(s)=-\sqrt{2\pi}\,\Phi^{-1}(s)$.
The function is concave. Its tangents at $\Phi(-x)$ for $x=0,1,2$ give
the majorant
\[
              f(s)=\min\{1,.210+2.51s,.022+5.02s\}.
\]
For $x=1,2$ the intercept is
$e^{-x^2/2}-x(\sqrt{\pi/2}-\int_0^x e^{-y^2/2}\,dy)$.
Even Taylor truncation through order 18 in $y^2/2$ bounds the
exponential and its integral from above. After replacing $I$ by $f$,
decrease any coordinate above $79/251$ to that value. This preserves
$f$ there and can only increase the other factors. Split each coordinate
at $94/1255$. The expressions are affine in each coordinate separately
on each resulting box. The three possible endpoint values of each of
$a_j,b_j$ give nine choices per slot and 165 unordered triples with
repetition. The maxima computed by \texttt{mixed/rates.py} are
$11456404/23625375$ and $183806177/236253750$, respectively.

\paragraph{Integrating the derivative bounds.}
The gain and loss sums each obey the single-boundary estimate, so
$|F'|\le L_i A_i z_i$. Given a boundary at $Z_j=r$, the remaining
coordinates have mean $-r/(i-1)$ and the same zero-sum law after
centering. Their new speeds are at most $iz_i/(i-1)$. Write
\[
 B_i^{(1)}=.243i/\sigma_i^2,\qquad
 B_i^{(2)}=(.4i)^2/(\sigma_i\sigma_{i-1}).
\]
Thus $-F''/z_i^2$ is at most
$R_i^*=B_i^{(1)}+2D_{i-1} B_i^{(2)}$ when free and
$S_i^*=B_i^{(1)}+L_{i-1}B_i^{(2)}$ when pinned.
The first term counts the single adverse density derivative in each
slot. The second uses the conditional event bounds.

The derivative of the root density has integral in absolute value
below $.8$. Its second derivative integrates to zero, so against a
function in $[0,1]$ it costs at most $2\phi(1)<.486$ in either
direction. For the opposing credit the sum coordinate translates
at speed $\sqrt{2/(1+\rho_{ij})}$, giving a cost at most
$4\phi(1)/(1+\rho_{ij})<.59$. If $\pi_i$ bounds the pinned mass
from below, it therefore suffices to bound
\[
 \max_{4\le i\le8}\frac2i
 \left(\big((1-\pi_i)R_i^*+\pi_i S_i^*\big)z_i^2
             +1.6L_i A_i z_i+.486\right)+.59 .
\]
Use $\pi_i=0$ in the first range. In each later range let $t_i$ be
$T_i$ at the start of that range and take $\pi_i=.5+.4\min(0,t_i)$.
In the last range for degree eight add $.398t_8$ since $t_8=3/64$
and $\phi>.398$ on $[0,3/64]$. The rational check in
\texttt{mixed/rates.py} rounds square roots outwards at scale $10^{12}$.
Even replacing $.486,.779$ in $L_n,D_n$ by $.5,.8$ and counting
both free density derivatives gives bounds below $2.285$ and $1.880$
in the first two ranges. In the last range the five bounds in order
of increasing degree are at most
$1.731721,1.661570,1.666099,1.722156,1.789626$.
This proves the choices of $M$.

\paragraph{Checking a piece.}
For records giving a single gross cap $c$, the original chord allowance
of Appendix~\ref{time} is at least $8.14w^2/8$. Indeed substituting
$i=j=8$ in that estimate gives a coefficient above $8.141$, as checked
in \texttt{mixed/rates.py}. The original speed increment of $10^{-10}$
covers parameter errors below $10^{-13}$, and even reducing each positive
decimal constant by a relative $10^{-12}$ changes the coefficient by less
than $10^{-9}$. The gross cap includes this allowance on the larger
endpoint. Thus $c-8.14w^2/8$ bounds both ends before applying
Appendix~\ref{refineprice}. Other records give separate endpoint bounds,
either before the common reduction or after the degree-specific reduction.

To maximize \eqref{pricechord} on a piece test both ends and also
$u=1/2+(b-a)/(8e)$ if it lies inside. For instance, record 26 has
$w=1/512$, gross cap $.11430045$ and reductions
$9994831\cdot10^{-12}$ and $10004967\cdot10^{-12}$ at its two ends.
Here $e=1.80/2^{21}$ and the maximum is interior. It equals
\[
 \frac{a+b}{2}+e+\frac{(b-a)^2}{16e}
 =\frac{51429342132404181521303}{450000000000000000000000}.
\]
Rounding upward to a multiple of $10^{-8}$ gives $\upperwidth$.

\subsection{Both unbounded tails}\label{tails}
At the left use all negative messages, for which the price per edge is at
most $\max_i 2\Phi(t-s_i)/i$. In mixed degrees take $t\le-3/4$.
In degrees at least five, $t-s_i<-5/8$, and in degree four $t-s_4<-25/32$.
The estimate
$\Phi(-z)\le1/2-.3989(z-z^3/6)$ at $z=5/8,25/32$ gives less than $.114$.
For regular degrees use $t\le-7/8$ and zero shift. The same estimate
gives less than $.4/i$.

For the last row, starting at $t_0$, fix all the partial steps through the
attainable table $a$ at $t_0$ in \emph{absolute} score coordinates.
They remain partial steps at any $t\ge t_0$, since adding positive pins can
only increase the response. This includes the first step from all negative.
In mixed degrees bound the vertex cost by its value $1-B$ with all vertices
pinned, since $C\le A$ in \eqref{response}. The opposing credit is unchanged.
Evaluate this price of $a$ with the same integrals and incidence prices.
There is no chord error. In regular degrees any conflict must see a negative
message. A union bound and omission of the opposing credit give a price per
edge at most $2\E M$, with the marginal taken at a uniform directed edge.
Integrate in the square and add $2H_i$ to the marginal before doubling.
This completes the proof of Proposition~\ref{uppercalc} with the interval lists
of Section~\ref{replay}.

\clearpage
\section{Removing vertices outside the core}\label{coreapp}

Fix an integer \(d\ge5\) and a real \(c>1/(d+1)\). For every graph \(G\) there is a graph \(H\), empty or with all degrees in \([4,d]\), such that \[
 |E(H)|\le |E(G)|+O_{c,d}(1),\qquad
 w(G)\le w(H)+c\big(|E(G)|-|E(H)|\big)+O_{c,d}(1)
\] for both \(w=\operatorname{pw}\) and \(w=\operatorname{tw}\). The same \(H\) works for both widths. Use width zero for the empty graph.

Call vertices of degree at most three low. Among the vertices of degree at most two, greedily choose a maximal independent set. Extend it to a maximal independent set \(I\) of low vertices. Erase \(I\) and make each old neighborhood \(N(v)\), \(v\in I\), a clique. Let \(P=\sum_{v\in I}\deg v\), let \(F\) count distinct new edges, and write \(S=P-F\) for the edge saving. We have \(S\ge0\), since \(\binom{i}{2}\le i\) for \(0\le i\le3\).

Restoring \textbf{all} of \(I\) costs at most one unit of width. Each clique \(N(v)\) occurs in a bag of the reduced decomposition, by the Helly property of intervals or subtrees. In a path decomposition insert a copy of that bag containing \(v\) immediately beside it. Each restored vertex gets its own copy, even if several use the same bag. In a tree decomposition attach such copies as leaves. Independence covers all the deleted edges by this construction. An isolated vertex can use any bag, with an empty bag supplied if necessary.

The graph immediately after this operation has \textbf{at most \(2S\) low vertices}. For a surviving vertex \(u\), let \(r_u\) be its number of neighbors in \(I\) and let \(f_u\) count the new edges incident to it. Then \(0\le f_u\le 2r_u\) and \[
                 \sum_u(2r_u-f_u)=2P-2F=2S .
\] If \(u\) is now low and originally had degree at least three, it has \(r_u\ge1\). This follows from maximality at old degree three and from the degree drop at larger old degree. Also \(\deg'(u)=\deg(u)-r_u+f_u\le3\) implies \(f_u\le r_u\). A surviving vertex originally of degree at most two has a selected neighbor of degree at most two by the first greedy step. That neighbor contributes at most one incident fill edge and every other selected neighbor at most two. Hence each remaining low vertex accounts for at least one summand. Prioritizing degrees zero through two matters. In a three-leaf star choosing the center alone leaves a low triangle with zero net edge saving.

Delete vertices of current degree at least \(d+1\) one at a time until none remain. Put each such vertex in all bags when restoring it. A phase costing \(q\) edges costs at most \(q/(d+1)\) in width. During a phase, at most \(q\) vertices can first become low and survive to its end, since each loses an edge to a deleted vertex.

Start with this high-degree deletion. Let \(\delta=c-1/(d+1)\) and \(B=\lceil\max(2/c,1/\delta)\rceil\). Whenever at least \(B\) low vertices remain, perform the independent-set operation and again delete high-degree vertices. If another independent-set round follows, the preceding round's \(S\) and ensuing phase's \(q\) satisfy \[
                 1\le(2S+q)/B\le cS+\delta q .
\] This pays for every independent-set round after the first. The remaining \(q/(d+1)\) pays for each high-degree phase. Summing gives width loss at most one plus \(c\) times the net number of edges removed. Each round removes vertices, so the procedure terminates.

There are now fewer than \(B\) deficient vertices, all of degree below four. For each missing incidence up to degree four, attach a fresh \(K_5\) by one edge from its chosen vertex to the deficient vertex. This adds at most \(44B\) edges and gives degrees in \([4,d]\). The graph before padding is a subgraph of \(H\). Thus the additive constant \(1+44Bc\) suffices in the width inequality. One can first add edges between pairs of nonadjacent deficient vertices. The remaining deficient vertices then form a clique of size \(j\le4\), with total deficiency at most \(j(5-j)\le6\). This sharpens the padding bound to \(2B+63\) edges, since each internal edge supplies two incidences and each residual incidence uses eleven edges.

Let \(C_w\) be the unrestricted per-edge limsup and let \(C_{w,[4,d]}\) be the corresponding limsup within the degree interval. Taking \(k\) to infinity and then \(c\) down to \(1/(d+1)\) gives \[
 C_{w,[4,d]}\le C_w\le \max\{1/(d+1),C_{w,[4,d]}\}.
\]

\paragraph{Consequences for the sharp constants.}
In particular $C_w=C_{w,[4,9]}$ for both widths, since
$C_w\ge\lowerwidth>1/10$ by Theorem~\ref{main}.
There is also a restriction on \emph{every} sequence for which
$k=|E(G)|\to\infty$ and $w(G)/k\to C_w$.
Apply the reduction with $d=9$, $c=.101$. For the resulting graphs $H$ we have
$w(H)\le C_w |E(H)|+o(k)$ by the definition of the limsup, including
the case of bounded edge counts. Consequently
\[
          (C_w-c)(k-|E(H)|)\le o(k).
\]
Thus $|E(H)|=k+o(k)$, $w(H)=w(G)+o(k)$ and the total of all edge
savings, before the bounded padding, is $o(k)$.

In the original graphs all but $o(k)$ edges therefore have both degrees
in $[3,9]$. Indeed, if the initial high-degree phase deletes $q$ edges,
each surviving vertex of original degree at least ten has lost an edge.
At most $q$ such vertices survive, incident to at most $9q$ remaining edges.
Also at most $q$ surviving vertices of original degree one or two were affected
by this phase. Among the rest, maximality of the first greedy selection accounts
for at most three such vertices per selected vertex of degree one or two.
Each selection of positive degree at most two saves at least one edge in $S$.
If there is no selection round there are fewer than $B$ low vertices.
This proves the claim. Finally, if $C_w>\regwidth$, the estimate in
Section~\ref{ordering} shows that every set meeting all edges between
different degrees in an extremizing sequence must have size at least
$(C_w-\regwidth)k-o(k)$.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{linkedtitles}
{\small\bibliography{references}}
\end{document}